\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\PassOptionsToPackage{expansion=false}{microtype}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The number of simple designs of polynomial index},pdfauthor={Emma Vine},
  pdfsubject={Asymptotic enumeration of simple t-designs},
  pdfkeywords={simple t-design, triple system, asymptotic enumeration, Fourier inversion, local limit theorem}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}

\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dv}{div}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}

\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cO}{\mathcal O}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cL}{\mathcal L}
\newcommand{\cJ}{\mathcal J}
\newcommand{\bT}{\mathbb T}
\newcommand{\tp}{\mathsf T}
\newcommand{\pL}{L^{O(1)}}
\newcommand{\ls}{\lambda_*}
\newcommand{\lone}[1]{\lvert#1\rvert_1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The count for fixed $t<q$ and the formula for triple systems have been verified in Lean~4, the other counts have not.}
\newcommand{\leansection}{%
\section*{Formal verification}
We used Lean 4.36.0 and Mathlib v4.36.0. The code is in the folder \path{design-enumeration/lean} at
\url{https://github.com/emmavine/asymptotic-combinatorics}. All names below are in the namespace \texttt{DesignCount}.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Statement & Declaration & Scope \\
\midrule
\Cref{thm:main}, \eqref{eq:main} & \texttt{main} & The number, for every $P>0$ and $J>(P+t)/\alpha$ \\
\Cref{thm:main}, size of $\gamma_j$ & \texttt{correction\_bound} & Each $j\ge1$ \\
\Cref{thm:triples} & \texttt{triple\_all} & As stated \\
Consequence & \texttt{coarse\_all} & $\log D_{t,q}=\log\mathcal G_{t,q}+O(N/\ls^{1-\delta})$, $\delta>0$ fixed \\
Consequence & \texttt{existence\_all} & Designs exist for these $\lambda$ and large $n$ \\
\Cref{lem:det} & \texttt{det\_gram} & As stated \\
\Cref{lem:pi}, value of $\gamma_1$ & \texttt{first\_correction} & $n\ge12$, $0<\lambda<n-2$ \\
\Cref{lem:gammatwo} & \texttt{second\_correction} & $n\ge12$, $0<\lambda<n-2$ \\
\bottomrule
\end{tabular}
\end{center}
A design is a set of subsets of \texttt{Fin n}, all of size $q$, and its number is the number of these sets. The matrix $\Pi$ is
defined as $A(A^\tp A)^{-1}A^\tp$, the vector $\xi$ has the Gaussian law of Mathlib with covariance $\Pi/v$, and $\gamma_j$ is the real
part of the coefficient of $z^{2j}$ in the formal logarithm \eqref{eq:recipe}. That this coefficient is real is proved here but not stated
separately in Lean. Each error term is stated with a constant $C$ and a threshold $n_0$ that do not depend on $\lambda$. Neither is
given explicitly. The proofs use only the standard axioms of Lean.

\emph{What is not formalized.} \Cref{thm:general}, with several colours, an incomplete host and probabilities that vary with the block, is not
formalized. Nor are its consequences \cref{thm:count,cor:partitions,thm:avoid}, and \cref{prop:realize}. The formal proof
treats the complete host and two colours with constant probabilities. \Cref{cor:threshold} is not formalized either: the two-sided bound for
$\gamma_1$ is missing, and only the weaker estimate for the logarithm in the table is proved. The numbers in \cref{sec:numerics}
were computed by ordinary programs.

\emph{Differences between the two proofs.} The formal proof has the same main steps, namely the basis of Bier, Fourier inversion, a change of variables that
removes the corrections, a deformation of the torus, and a comparison localized on the large coordinates. It differs from the text in the following points.
\begin{itemize}
\item In \cref{sec:expansion} the formal proof does not use controlled polynomials. It repeats one analytic step for holomorphic functions that
are bounded in the norm $\norm\cdot_\infty$. The constant reached after a fixed number of steps is a
holomorphic function of $z$ on a disc whose radius does not depend on $n$, and Cauchy's estimate gives the size of the $\gamma_j$.
\item The sum over $i,k$ in $\cL$ is bounded as follows. Let $s$ be a vector of independent uniform signs. Then
$\Sigma=\E s(\Sigma s)^\tp$, so $\sum_{i,k}\Sigma_{ik}Q(e_i,e_k)=\E Q(s,\Sigma s)$ for every bilinear form $Q$. If $\abs{Q(x,y)}\le\norm x_\infty\norm y_\infty$ for all
$x,y$, this is at most the largest line sum of $\Sigma$, whatever the dimension.
\item The Taylor coefficients of the constant are identified with the $\gamma_j$ by a deformation of $\R^N$ for fixed $n$ and $z\to0$, in place of the
formal identity \eqref{eq:invariance}.
\item The bound for the inverse matrix comes from an exact triangular system for the sums of a vector over the $t$-sets that contain a given set. It
replaces \cref{lem:inverse}.
\item In the stability estimate the compactness argument is replaced by an identity that writes a multiple of each coordinate as
an integer combination of block sums, averaged over the permutations of $[n]$.
\item The cutoff is applied to the coordinates $\theta_a$ and not to the sums $\theta_B$. The deformation formula \eqref{eq:stokes} is proved by
changes of variables of the real torus and analytic continuation, without differential forms.
\item Outside the boxes both integrands in the comparison have the same displacement, so that \cref{lem:local} is not needed.
\item The second correction is computed from a recurrence for the moments, obtained by integration by parts, and from direct estimates of the sums over
blocks. \Cref{lem:diagram} is not formalized.
\end{itemize}
}
\newcommand{\programsplace}{the folder \path{design-enumeration/verification} of the
repository \url{https://github.com/emmavine/asymptotic-combinatorics}}

\begin{document}
\title{The number of simple designs of polynomial index}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
How many simple $t$-$(n,q,\lambda)$ designs are there on $n$ labelled
points? For fixed $t<q$ we determine this number with relative error
$O(n^{-P})$, for any fixed $P$, whenever $\lambda$ and
$\binom{n-t}{q-t}-\lambda$ are at least a fixed positive power of $n$
and the divisibility conditions hold. The answer is a Gaussian factor
times the exponential of a finite sum of computable corrections.
In this range the Gaussian factor alone is asymptotically correct exactly when $\lambda$ and
$\binom{n-t}{q-t}-\lambda$ are much larger than $n^t$, so never for $q\le2t$.
For triple systems, $t=2$ and $q=3$, we give an explicit asymptotic
formula when $\lambda$ and $n-2-\lambda$ are at least
$n^{2/3+\varepsilon}$. We also count, in terms of the solution of a system of equations, the designs that contain one given
sparse family of blocks and avoid another, and we count the partitions of all
$q$-sets into designs. The proof is by Fourier inversion. A polynomial
deformation of the contour removes the corrections near the points where
the integrand is largest, and a comparison localized on the large
coordinates controls the rest of the torus. Bounded index, in particular Steiner
systems, is not covered.
\leanabstract
\end{abstract}
\maketitle
\section{Introduction}

A simple $t$-$(n,q,\lambda)$ design is a family of $q$-subsets of
$[n]=\{1,\dots,n\}$, called blocks, such that every $t$-subset lies in
exactly $\lambda$ blocks. Simple means that no block is repeated. How
many such designs are there on $n$ labelled points? For triple systems,
where $t=2$ and $q=3$, the following theorem answers the question when
$\lambda$ is not too small.

\begin{theorem}\label[theorem]{thm:triples}
Fix $\varepsilon>0$. Let $n\to\infty$ and let $\lambda$ be an integer with
$\lambda(n-1)$ even and $3\mid\lambda\binom n2$. Put
$\ls=\min(\lambda,n-2-\lambda)$,
\[
 p=\frac{\lambda}{n-2},\qquad v=p(1-p),\qquad
 H(p)=-p\log p-(1-p)\log(1-p),
\]
and suppose $\ls\ge n^{2/3+\varepsilon}$. The number of simple
$2$-$(n,3,\lambda)$ designs on $[n]$ is
\begin{equation}\label{eq:triples}
\begin{split}
 D_{2,3}(n,\lambda)={}&
 \frac{3\cdot2^{n-1}}
 {(2\pi v)^{\binom n2/2}
  \sqrt{3(n-2)\,[2(n-3)]^{n-1}(n-4)^{\binom n2-n}}}\\
 &\times\exp\left(\binom n3H(p)-\frac{(5+1/v)n+13+1/v}{24}\right)
 \left(1+O_\varepsilon\Bigl(\frac{n^2}{\ls^3}\Bigr)\right),
\end{split}
\end{equation}
uniformly in $\lambda$.
\end{theorem}

When $p$ stays away from $0$ and $1$ the relative error is $O(1/n)$.
The arithmetic conditions are the obvious necessary ones, from counting
the blocks through a point and all the blocks. The term in $n$ in the
second exponential cannot be dropped, since it tends to $-\infty$.

\subsection{The general count}
Fix integers $1\le t<q$ and write
\[
 N=\binom nt,\quad M=\binom nq,\quad d=\binom{n-t}{q-t},\quad
 b=\binom qt,\quad h_i=\binom ni-\binom n{i-1}\ (0\le i\le t),
\]
with $\binom n{-1}=0$. Thus $d$ is the largest possible index, $Nd=Mb$
and $\sum_{i\le t}h_i=N$. Counting pairs of blocks and $t$-sets through
an $i$-set shows that a $t$-$(n,q,\lambda)$ design can exist only if
\begin{equation}\label{eq:divisible}
 \binom{q-i}{t-i}\ \Bigm|\ \lambda\binom{n-i}{t-i}
 \qquad(0\le i\le t).
\end{equation}
For $0<\lambda<d$ put $p=\lambda/d$, $v=p(1-p)$,
$\ls=\min(\lambda,d-\lambda)$ and
\begin{equation}\label{eq:gauss}
 \mathcal G_{t,q}(n,\lambda)=(2\pi v)^{-N/2}e^{MH(p)}
 \prod_{i=0}^t\left(\binom{q-i}{t-i}\Big/\binom{n-t-i}{q-t}\right)^{h_i/2}.
\end{equation}

\begin{theorem}\label[theorem]{thm:main}
Fix $1\le t<q$, $\alpha\in(0,1)$ and $P>0$, and let $J$ be an integer with
$J>(P+t)/\alpha$. Uniformly in the integers $\lambda$ with
\eqref{eq:divisible} and $\ls\ge n^\alpha$, the number of simple
$t$-$(n,q,\lambda)$ designs on $[n]$ is
\begin{equation}\label{eq:main}
 D_{t,q}(n,\lambda)=\mathcal G_{t,q}(n,\lambda)
  \exp\left(\sum_{j=1}^J\gamma_j\right)
  \bigl(1+O(n^{-P})\bigr).
\end{equation}
Here $\gamma_j=\gamma_j(n,\lambda)$ is the real number given by the finite
computation \eqref{eq:recipe}, and $\abs{\gamma_j}=O_j(N/\ls^j)$.
\end{theorem}

The constants implied by $O$ depend on $t,q,\alpha,P,J$. The numbers
$\gamma_j$ do not depend on $J$. We describe them now. Let $\Pi$ be the
orthogonal projection of $\R^M$, with coordinates indexed by the
$q$-sets, onto the span of the $N$ vectors
$(\ind_{a\subset B})_B$, $\abs a=t$. Let $\xi=(\xi_B)$ be a centred
Gaussian vector with covariance $\Pi/v$, and let $\kappa_r$ be the
cumulants of a Bernoulli variable of mean $p$, so that
$\log(1-p+pe^u)=\sum_{r\ge1}\kappa_ru^r/r!$. Then $\gamma_j$ is the
coefficient of $z^{2j}$ in the formal logarithm
\begin{equation}\label{eq:recipe}
 \log\E\exp\left(\sum_{r=3}^{2j+2}z^{r-2}\,\frac{\ii^r\kappa_r}{r!}
      \sum_B\xi_B^r\right).
\end{equation}
One expands the exponential as a power series in $z$ and takes Gaussian
moments, so only finitely many moments enter and no convergence is
involved. The entry $\Pi_{BC}$ depends only on $\abs{B\cap C}$ and is a
rational function of $n$. Thus each $\gamma_j$ can be computed once and
for all. For example
\begin{equation}\label{eq:gammaone}
 \gamma_1=-\frac{bN}{4d}-\frac{1-4v}{12v}\sum_{B,C}\Pi_{BC}^3
 =-\frac Nd\left(\frac b4+\frac{1-4v}{12v}\right)
  \left(1+O\Bigl(\frac1n\Bigr)\right).
\end{equation}

If $p$ is bounded away from $0$ and $1$, then
$\gamma_j=O(n^{t-j(q-t)})$ and the terms with $j\le t/(q-t)$ suffice for a
relative error $O(1/n)$. For $q=t+1$ these are the first $t$ terms. For
$q>2t$ there are none. The next statement gives the exact range in which
the corrections can be forgotten.

\begin{corollary}\label[corollary]{cor:threshold}
Fix $t<q$ and $\alpha\in(0,1)$. Uniformly in the $\lambda$ with
\eqref{eq:divisible} and $\ls\ge n^\alpha$,
\[
 \log\frac{D_{t,q}(n,\lambda)}{\mathcal G_{t,q}(n,\lambda)}
 =\gamma_1+O\left(\frac N{\ls^2}\right)+O\left(\frac1{n^{q}}\right),
 \qquad -C\frac N\ls\le\gamma_1\le-c\frac N\ls
\]
for large $n$, where $c,C>0$ depend only on $t,q$. In particular
$D_{t,q}(n,\lambda)\sim\mathcal G_{t,q}(n,\lambda)$ if and only if
$\ls/n^t\to\infty$. This never happens when $q\le2t$.
\end{corollary}

\subsection{Designs containing or avoiding given blocks}
The method does not use the symmetry of the problem. Here is one
consequence.

\begin{theorem}\label[theorem]{thm:avoid}
For fixed $1\le t<q$ there is $c>0$ with the following property. Fix
$\alpha\in(0,1)$. Let $n$ be large, let $\lambda$ satisfy \eqref{eq:divisible}
and $\ls\ge n^\alpha$, and let $\cF_0,\cO$ be disjoint families of
$q$-subsets of $[n]$ such that every $t$-set lies in at most $c\ls$
members of each. Then there is a simple $t$-$(n,q,\lambda)$ design that
contains $\cF_0$ and is disjoint from $\cO$. The number of these designs
is given with relative error $O(n^{-P})$, for any fixed $P$, by
\cref{thm:count} applied as in \eqref{eq:avoidparams}.
\end{theorem}

The last statement is not an explicit formula. The probabilities of the blocks
are defined there by the solution of a system of equations.

\Cref{sec:general} states a more general theorem. It gives the
probability that independent random colours on the blocks produce
prescribed degrees at all $t$-sets. The colour probabilities may vary
from block to block and the number of colours may grow slowly with $n$. In that
theorem one is given probabilities for which the prescribed degrees are
exactly the expected degrees. Whether they exist is a separate question.
\Cref{prop:realize} answers it for two colours when the degrees are
nearly proportional to those of the host. We have no general criterion.
Another consequence is the number of ordered partitions of all
$q$-sets into designs of given indices (\cref{cor:partitions}).

\subsection{What is not covered}\label{ss:limits}
The index must be at least a fixed power of $n$. Steiner systems, which have
$\lambda=1$, and all designs of bounded index are out of reach of our
method: the events ``the degree of $a$ is $\lambda$'' are then not governed by a
Gaussian. Each value of $\alpha>0$ is allowed, but the number of
corrections needed grows like $t/\alpha$, and nothing is claimed for
$\lambda=n^{o(1)}$. We give no explicit bound for how large $n$ must be.
\Cref{sec:numerics} compares \eqref{eq:triples} with exact numbers for
$n\le12$, where the agreement is only moderate.

\subsection{Earlier work}\label{ss:earlier}
\emph{Large block size.} Kuperberg, Lovett and
Peled~\cite[Theorem~1.4]{KLP} proved that
$D_{t,q}(n,\lambda)=(1+\delta)\,\mathcal G_{t,q}(n,\lambda)$ when the number
of blocks $\lambda M/d$ and the number $M-\lambda M/d$ of blocks left out
are both at least $(cn/t)^{ct}$, for an absolute
constant $c$ that is not specified. The error $\delta$ is at most
$(cn/t)^{ct}$ divided by the smaller of these two numbers. So
the Gaussian factor is theirs, and their theorem is uniform in $t$ and $q$,
which ours is not. Since there are at most $n^q$ blocks, for fixed $t$ and
$q$ and large $n$ their hypothesis forces $q\ge ct$. \Cref{cor:threshold}
shows that some such restriction is necessary for a formula without
corrections, and \cref{thm:main} gives the count for the
remaining fixed pairs $(t,q)$, among them triple systems. Lovett, Rao and
Vardy~\cite{LRV} extended the method to partitions of all $q$-sets into
designs, for $q>12t$ and large $n$.

\emph{Small index.} Keevash~\cite{Keevash} showed that the number of
Steiner triple systems is $(n/e^2+o(n))^{n^2/6}$, which Wilson had
conjectured, and gave estimates of this logarithmic type for more general designs.
His later paper~\cite{KeevashII} has approximate counts for many other
structures. For $\lambda=1$ much more
precise results were announced recently by Kurz in three preprints, of which we
have read only the public summaries: an asymptotic
formula for the number of Steiner triple systems~\cite{KurzSTS}, a
formula for triangle decompositions of nearly complete
graphs~\cite{KurzHost}, and a maximum-entropy count of designs in dense
hosts, on a logarithmic scale~\cite{KurzMax}. These results concern
index one and do not overlap with ours, which require $\lambda\ge n^\alpha$.

\emph{Degrees of points.} For $t=1$ the objects are regular hypergraphs.
For graphs, $(t,q)=(1,2)$, McKay and Wormald~\cite{MW} found the asymptotic
formula for dense degree sequences by the saddle-point method, and
Liebenau and Wormald~\cite{LW} closed the gap between sparse and dense
degrees. Isaev and McKay~\cite{IM} obtain arbitrary precision for
factors of dense expanding graphs with average degree any power of $n$. This
contains the case $(1,2)$ of \cref{thm:main}. They also
point out that in this range the integral away from the dominant
regions cannot be estimated by the integral of the absolute value,
and they give a method for this situation. We meet the same
difficulty for larger $t$ and treat it differently. Greenhill, Isaev,
Makai and McKay~\cite{GIMM} count uniform hypergraphs with given
degrees when the number of edges is sufficiently large. Kam\v{c}ev, Liebenau and
Wormald~\cite{KLW} treat regular $q$-uniform hypergraphs, $q\ge3$, with at most a small constant
proportion of all $q$-sets. The theorem of~\cite{KLP} also applies to regular hypergraphs, and
Isaev, Makai and McKay~\cite{IMM} count regular multipartite hypergraphs.
These results have $t=1$. For $t\ge2$
each variable of the Fourier integral is attached to a $t$-set, two
variables interact with a strength that depends on the size of their
intersection, and the number $N$ of variables is much
larger than the size of the ground set.

\emph{Fixed point set.} When $n$ and $q$ are fixed and the number of
blocks tends to infinity, with repetitions allowed, Montgomery~\cite{Montgomery}
gives the asymptotic number of incidence matrices of balanced incomplete block
designs.

\subsection{Method}\label{ss:method}
Choose each $q$-set independently with probability $p$. All designs of
index $\lambda$ are then equally likely, with probability $e^{-MH(p)}$
each, so it suffices to find the probability that every $t$-set has
degree $\lambda$. This is an integral over a torus of dimension $N$. The integrand
has absolute value one exactly at the points of a finite group $\Gamma$, which we find
from a basis of the integer functions on $t$-sets due to
Bier~\cite{Bier}, related to the diagonal form of Wilson~\cite{Wilson}. The
integrand is the same near each of these points.

Near $0$ it is a Gaussian times $\exp(\text{cubic}+\text{quartic}+\cdots)$.
The corrections can be as large as $\pm n^{t-\alpha}$, so the exponential may
not be expanded. Instead we look for a polynomial change
of variables that turns the integrand, Jacobian included, into an exact Gaussian times a constant, up to
$O(n^{-P-1})$. The change is found order by order, and the constant is
$\exp(\sum\gamma_j)$. The point is to bound it in a dimension that is a
power of $n$. All estimates are made on sums of absolute values along
the rows and columns of the matrices involved, and these sums are bounded up to arbitrarily small powers of $n$ (\cref{lem:inverse} and \cref{ss:controlled}).

Since the constant $\exp(\sum\gamma_j)$ can be exponentially small, a bound for the
absolute value of the original integrand away from $\Gamma$ is
useless. We extend the change of variables to a deformation of the
whole torus that respects the periods. Then at each point we
compare the deformed integrand with its value at the point
obtained by setting the large coordinates to $0$. The loss on
the large coordinates beats all errors, which are localized near the same
coordinates (\cref{sec:outside}).

\Cref{sec:general} states the general theorem and derives
\cref{thm:main}. \Cref{sec:lattice,sec:stability} deal with the incidence
matrix, \cref{sec:expansion} with the change of variables, and
\cref{sec:contour,sec:outside} with the integral. In \cref{sec:realizing}
we construct the probabilities needed for unequal degrees. The corrections
are computed in \cref{sec:corrections}.

\section{The general theorem and its consequences}\label{sec:general}

\subsection{Setting}
Throughout $1\le t<q$ are fixed. Let $\cA$ be the set of $t$-subsets and
$\cB$ the set of $q$-subsets of $[n]$. The letters $a,a'$ denote elements of
$\cA$, and $B,C$ elements of $\cB$, called blocks. The numbers $N,M,d,b,h_i$ are as in the
introduction. Let $\cE\subset\cB$ be a family of available blocks, the \emph{host}.
We always assume that
\begin{equation}\label{eq:host}
 \text{every $a\in\cA$ lies in at most $c_*d$ blocks of $\cB\setminus\cE$,}
\end{equation}
where $c_*=c_*(t,q)>0$ is the constant of \cref{prop:stability}. Let
$A=(\ind_{a\subset B})_{B\in\cE,a\in\cA}$ be the incidence matrix. For a
vector $x=(x_a)$, whose entries may themselves be vectors, we write
$x_B=\sum_{a\subset B}x_a$.

Let $m\ge1$. The blocks of $\cE$ receive independent colours in
$\{0,1,\dots,m\}$, and $B$ receives colour $j$ with probability
$p_{Bj}>0$, where $\sum_jp_{Bj}=1$. Colour $0$ plays a special role. For
designs it means that the block is absent. Let $X_B\in\R^m$ be the $j$-th
unit vector when $B$ has colour $j\ge1$, and $0$ when it has colour $0$.
Let $V_B$ be the covariance matrix of $X_B$. We assume that the expected degrees
\begin{equation}\label{eq:margins}
 k_{aj}=\sum_{B\in\cE,\,B\supset a}p_{Bj}\qquad(a\in\cA,\ 1\le j\le m)
\end{equation}
are integers and that
\begin{equation}\label{eq:arith}
 \binom{q-i}{t-i}\ \Bigm|\ \sum_{a\supset S}k_{aj}
 \qquad(S\subset[n],\ \abs S=i\le t,\ 1\le j\le m).
\end{equation}
Condition \eqref{eq:arith} holds for the degrees of any colouring, since a
block containing $S$ contains $\binom{q-i}{t-i}$ of the sets $a\supset S$.
Put
\begin{equation}\label{eq:QK}
 x^\tp\cQ x=\sum_{B\in\cE}x_B^\tp V_Bx_B\quad(x\in\R^{D}),\qquad
 D=mN,\qquad K=\prod_{i=0}^t\binom{q-i}{t-i}^{h_i}.
\end{equation}

Near $0$ let
\begin{equation}\label{eq:cumulants}
 \log\E\exp\bigl(\ii(X_B-\E X_B)^\tp u\bigr)=\sum_{r\ge2}f_{B,r}(u),
 \qquad f_{B,2}(u)=-\tfrac12u^\tp V_Bu,
\end{equation}
with $f_{B,r}$ a homogeneous polynomial of degree $r$. Let $G$ be a centred Gaussian vector in $\R^D$ with covariance
$\cQ^{-1}$, and define $\gamma_j$ for $j\ge1$ as the coefficient of
$z^{2j}$ in the formal power series
\begin{equation}\label{eq:gammageneral}
 \log\E\exp\left(\sum_{r\ge3}z^{r-2}\sum_{B\in\cE}f_{B,r}(G_B)\right).
\end{equation}
We will see that $\cQ$ is invertible, that the coefficients of odd powers of $z$ vanish, and that the
$\gamma_j$ are real.

\emph{Sizes.} Different colours may have probabilities of different orders of magnitude.
Choose numbers $0<w_j\le1$ for $1\le j\le m$, and let
\begin{equation}\label{eq:sizes}
 w=\min_jw_j,\qquad g=wd,\qquad
 L=2+m+\max_{B\in\cE,\,j\ge1}\max\Bigl(\frac{p_{Bj}}{w_j},\frac{w_j}{p_{Bj}}\Bigr)
     +\max_{B\in\cE}\frac1{p_{B0}}.
\end{equation}
Thus $w_j$ is the order of magnitude of the probability of colour $j$, and
$g$ is that of the smallest expected degree among the colours $j\ge1$.

\begin{theorem}\label[theorem]{thm:general}
Fix $1\le t<q$, $\alpha\in(0,1)$ and $P>0$. There are an integer $J$ and a
number $\delta>0$, depending only on these parameters, such that the
following holds for $n\ge n_0(t,q,\alpha,P)$. Assume \eqref{eq:host},
that the $k_{aj}$ are integers satisfying \eqref{eq:arith}, and that
\begin{equation}\label{eq:range}
 g\ge n^\alpha,\qquad L\le n^\delta.
\end{equation}
Then the probability that for all $a\in\cA$ and $1\le j\le m$ exactly
$k_{aj}$ blocks of $\cE$ containing $a$ have colour $j$ is
\begin{equation}\label{eq:general}
 \frac{K^m}{(2\pi)^{D/2}\sqrt{\det\cQ}}
 \exp\left(\sum_{j=1}^J\gamma_j\right)\bigl(1+O(n^{-P})\bigr).
\end{equation}
Moreover $\abs{\gamma_j}\le C_jL^{C_j}Dg^{-j}$ for $j\le J$, with $C_j$ depending only on $t,q,\alpha,P$.
\end{theorem}

The sections up to \cref{sec:outside} prove this theorem. We stress that the
probabilities $p_{Bj}$ are part of the data: they must reproduce
the prescribed degrees exactly through \eqref{eq:margins}.

\subsection{Counting}
Suppose that there are real numbers $u_{aj}$ with
\begin{equation}\label{eq:exponential}
 \log\frac{p_{Bj}}{p_{B0}}=\sum_{a\subset B}u_{aj}
 \qquad(B\in\cE,\ 1\le j\le m).
\end{equation}
Write $H(p_B)=-\sum_{j=0}^mp_{Bj}\log p_{Bj}$.

\begin{lemma}\label[lemma]{lem:entropy}
Under \eqref{eq:margins} and \eqref{eq:exponential}, every colouring of $\cE$ with degrees
$k_{aj}$ has probability $\exp(-\sum_{B\in\cE}H(p_B))$.
\end{lemma}
\begin{proof}
The logarithm of the probability of a colouring is
$\sum_B\log p_{B0}$ plus the sum of $u_{aj}$ times the degree of $a$ in
colour $j$. It is therefore the same number for all colourings with the prescribed
degrees, and this number is also the expectation of the logarithm
under the product measure, because $k_{aj}$ is the
expected degree.
\end{proof}

Hence the number of such colourings is \eqref{eq:general} multiplied by
$\exp(\sum_BH(p_B))$. For two colours the probabilities can be
constructed when the degrees are nearly proportional to
$d_a=\#\{B\in\cE:B\supset a\}$.

\begin{theorem}\label[theorem]{thm:count}
Fix $1\le t<q$. There is $c_3=c_3(t,q)\in(0,1)$ such that the following holds for
fixed $\alpha\in(0,1)$, $P>0$ and integer $J>(P+t)/\alpha$. Let $\cE$ satisfy \eqref{eq:host}, let
$0<p<1$ and $p_*=\min(p,1-p)$ with $p_*d\ge n^\alpha$, and let $(k_a)_{a\in\cA}$ be
integers with $\binom{q-i}{t-i}\mid\sum_{a\supset S}k_a$ for $\abs S=i\le t$
and
\begin{equation}\label{eq:near}
 \abs{k_a-p\,d_a}\le c_3p_*d\qquad(a\in\cA).
\end{equation}
For large $n$ there is a unique vector $u\in\R^\cA$ such that the numbers
$p_B=(1+e^{-u_B})^{-1}$ satisfy $\sum_{B\in\cE,B\supset a}p_B=k_a$
for all $a$. Let $v_B=p_B(1-p_B)$. The number of families $\cF\subset\cE$ in which each
$a\in\cA$ lies in exactly $k_a$ members is
\begin{equation}\label{eq:count}
 \frac{K\exp\bigl(\sum_{B\in\cE}H(p_B)\bigr)}
  {(2\pi)^{N/2}\sqrt{\det(A^\tp\diag(v_B)A)}}
  \exp\left(\sum_{j=1}^J\gamma_j\right)\bigl(1+O(n^{-P})\bigr),
\end{equation}
where $\gamma_j$ is given by \eqref{eq:gammageneral} with $m=1$ and $p_{B1}=p_B$, and
$\abs{\gamma_j}=O_j(N(p_*d)^{-j})$.
\end{theorem}
\begin{proof}
\Cref{prop:realize} provides $u$, its uniqueness, and the
bounds $e^{-1}\le p_B/p\le e$ and $e^{-1}\le(1-p_B)/(1-p)\le e$. Suppose first
$p\le1/2$. Apply \cref{thm:general} with $m=1$, $p_{B1}=p_B$ and $w_1=p$. Then
$g=pd$ and $L\le3+e+2e$ is bounded, so \eqref{eq:range} holds for large
$n$. \Cref{lem:entropy} gives
\eqref{eq:count} for the integer $J_0$ of \cref{thm:general}, with the
stated bounds for $\gamma_j$. These bounds hold for every
$j$: apply the theorem with larger $P$, for which $J_0$ increases.
For $j>(P+t)/\alpha$ we get $\gamma_j=O(n^{t-\alpha j})$, which is $O(n^{-P})$.
So any $J>(P+t)/\alpha$ can replace $J_0$.

If $p>1/2$, count the complements $\cE\setminus\cF$. They have degrees $d_a-k_a$ and
probabilities $1-p_B$. The divisibility conditions hold because
$\sum_{a\supset S}d_a$ is $\binom{q-i}{t-i}$ times the number of blocks of
$\cE$ containing $S$. All the factors in \eqref{eq:count} are unchanged.
For $\gamma_j$ this is because passing to the complement replaces $f_{B,r}(u)$ by
$f_{B,r}(-u)$, and $-G$ has the same law as $G$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
Take $\cE=\cB$, $p=\lambda/d$ and $k_a=\lambda$ in \cref{thm:count}. Then
$d_a=d$, $p_*d=\ls$, and $p_B=p$ for all $B$ by uniqueness, with
$u$ constant. Since $\sum_{a\supset S}\lambda=\lambda\binom{n-i}{t-i}$, the divisibility condition
is \eqref{eq:divisible}. By \cref{lem:det},
\[
 \det(vA^\tp A)=v^N\prod_{i=0}^t
  \left(\binom{q-i}{t-i}\binom{n-t-i}{q-t}\right)^{h_i},
\]
so $K/\sqrt{\det(vA^\tp A)}=v^{-N/2}\prod_i(\binom{q-i}{t-i}/\binom{n-t-i}{q-t})^{h_i/2}$
and the main factor in \eqref{eq:count} is $\mathcal G_{t,q}(n,\lambda)$.
Finally $G$ has covariance $(vA^\tp A)^{-1}$, so $(G_B)_B=AG$ has covariance
$v^{-1}A(A^\tp A)^{-1}A^\tp=\Pi/v$, and
$f_{B,r}(u)=\ii^r\kappa_ru^r/r!$ for $r\ge2$. Hence \eqref{eq:gammageneral} is \eqref{eq:recipe}.
\end{proof}

\begin{proof}[Proof of \cref{thm:avoid}]
Let $f_a$ and $o_a$ be the numbers of members of $\cF_0$ and $\cO$
containing $a$. Apply \cref{thm:count} with
\begin{equation}\label{eq:avoidparams}
 \cE=\cB\setminus(\cF_0\cup\cO),\qquad k_a=\lambda-f_a,\qquad p=\lambda/d.
\end{equation}
The families $\cF$ counted there are the sets $\cF'\setminus\cF_0$ for the
designs $\cF'$ in question. We have $d_a=d-f_a-o_a$, so $\cB\setminus\cE$ covers
each $a$ at most $2c\ls\le c_*d$ times if $c\le c_*/2$. Moreover
\[
 \abs{k_a-pd_a}=\abs{-(1-p)f_a+p\,o_a}\le c\ls\le c_3\ls=c_3p_*d
\]
if $c\le c_3$. For $\abs S=i$ the sum $\sum_{a\supset S}f_a$ is
$\binom{q-i}{t-i}$ times the number of members of $\cF_0$ containing $S$,
so the divisibility conditions hold. The expression \eqref{eq:count}
is positive for large $n$.
\end{proof}

\begin{corollary}\label[corollary]{cor:partitions}
Fix $1\le t<q$, $\alpha\in(0,1)$ and $P>0$. There are $J$ and $\delta>0$
such that the following holds for large $n$. Let $1\le m\le n^\delta$ and let
$\lambda_0,\dots,\lambda_m\ge n^\alpha$ be integers of sum $d$, each
satisfying \eqref{eq:divisible}, numbered so that $\lambda_0$ is the
largest. Put $p_j=\lambda_j/d$. The
number of ordered partitions of $\cB$ into simple
$t$-$(n,q,\lambda_j)$ designs, $0\le j\le m$, is
\[
 \frac{K^m\exp\bigl(-M\sum_{j=0}^mp_j\log p_j\bigr)}
 {(2\pi)^{mN/2}\,(p_0p_1\cdots p_m)^{N/2}\,\det(A^\tp A)^{m/2}}
 \exp\left(\sum_{j=1}^J\gamma_j\right)\bigl(1+O(n^{-P})\bigr).
\]
\end{corollary}
\begin{proof}
We have $p_0\ge1/(m+1)$. Apply \cref{thm:general} with $\cE=\cB$, $p_{Bj}=p_j$ and
$w_j=p_j$ for $j\ge1$. Here $g=\min_{j\ge1}\lambda_j\ge n^\alpha$ and $L\le2m+4$.
Relation \eqref{eq:exponential} holds with $u_{aj}=b^{-1}\log(p_j/p_0)$. The matrix
$V=\diag(p_1,\dots,p_m)-(p_ip_j)_{i,j}$ has determinant
$p_0p_1\cdots p_m$, and $\cQ=A^\tp A\otimes V$.
\end{proof}

\section{The incidence lattice}\label{sec:lattice}

For $0\le k\le n$ and $S\subset[n]$ let $[S]_k$ be the function on the
$k$-subsets of $[n]$ with $[S]_k(R)=1$ if $S\subset R$ and $0$ otherwise. Call
$S=\{s_1<\dots<s_i\}$ \emph{standard} if $s_j\ge2j$ for all $j$. Subsets of
standard sets are standard, since removing elements can only increase
the $j$-th smallest one. The next lemma is due to Bier~\cite{Bier}. We include a proof.

\begin{lemma}\label[lemma]{lem:basis}
The functions $[S]_k$, with $S$ standard and $\abs S\le\min(k,n-k)$, form a
basis of the $\Z$-module of integer functions on the $k$-subsets of
$[n]$. For $i\le n/2$ there are $h_i$ standard sets of size $i$.
\end{lemma}
\begin{proof}
We use induction on $n$. The cases $k=0$ and $n=0$ are clear. Let $1\le k\le n/2$.
Order rows ($k$-sets $R$) and columns (sets $S$) according to whether
they contain $n$. If $n\in S$ and $n\notin R$ the entry is zero, so the
matrix is block triangular. The block $n\notin R$, $n\notin S$ is the
matrix for $(n-1,k)$: the sizes allowed there are $\abs S\le\min(k,n-1-k)$, and if $n=2k$ a
standard $S$ of size $k$ has $s_k\ge2k=n$, so the sets $S$ of size $k$ do contain $n$. The
block $n\in R$, $n\in S$ is, after removing $n$, the matrix for
$(n-1,k-1)$: the condition on the last element $n$ of $S$ is $n\ge2\abs S$, which
holds, and $\min(k-1,n-k)=k-1$. Both blocks are unimodular by induction.

If $k>n/2$, replace $R$ by its complement $R^c$, of size $n-k<k$. Then
\[
 [S]_k(R)=\ind_{S\cap R^c=\varnothing}=\sum_{T\subset S}(-1)^{\abs T}[T]_{n-k}(R^c).
\]
All $T$ are standard, so the change from the functions $[T]_{n-k}$, which
form a basis by the case just proved, is triangular with diagonal
entries $\pm1$.

The number of standard sets of size at most $k\le n/2$ is therefore
$\binom nk$. Take differences.
\end{proof}

Let $A_0$ be the incidence matrix for $\cE=\cB$. If $\abs S=i\le t$ then
\begin{equation}\label{eq:eigen}
 A_0[S]_t=\binom{q-i}{t-i}[S]_q,
\end{equation}
because a block containing $S$ contains $\binom{q-i}{t-i}$ of the $t$-sets
$a\supset S$. Let $\bT=\R/2\pi\Z$. The matrix $A_0$ also acts from $\bT^\cA$
to $\bT^\cB$. Let $\Gamma\subset\bT^\cA$ be the kernel of this action.

\begin{lemma}\label[lemma]{lem:kernel}
Let $n\ge2q$ and $0\le t<q$. The real matrix $A_0$ is injective and $\abs\Gamma=K$, with $K$ as
in \eqref{eq:QK}. Every element of $\Gamma$ is a sum of elements
\begin{equation}\label{eq:generators}
 \theta\,[S]_t,\qquad \abs S=i\le t,\quad \theta\in\bT,\quad
 \binom{q-i}{t-i}\theta=0\ \text{in }\bT,
\end{equation}
and all the elements \eqref{eq:generators}, for arbitrary $S$, lie in $\Gamma$. In particular the
coordinates of every element of $\Gamma$ are multiples of $2\pi/h$, where
$h=\lcm_{0\le i\le t}\binom{q-i}{t-i}$.
\end{lemma}
\begin{proof}
By \cref{lem:basis} every $y\in\bT^\cA$ can be written in a unique way as
$\sum_S\theta_S[S]_t$ with $S$ standard, $\abs S\le t$ and $\theta_S\in\bT$.
Then $A_0y=\sum_S\binom{q-\abs S}{t-\abs S}\theta_S[S]_q$. The $[S]_q$ are part of a basis
of the integer functions on $\cB$, because $t<q\le n-q$. So $A_0y=0$ if and only if each coefficient is
zero. This gives the number of elements and the form of each of them. The same argument over $\R$
gives injectivity. The remaining claim follows from \eqref{eq:eigen}.
\end{proof}

\begin{lemma}\label[lemma]{lem:det}
For $n\ge 2q$,
\[
 \det(A_0^\tp A_0)=\prod_{i=0}^t
 \left(\binom{q-i}{t-i}\binom{n-t-i}{q-t}\right)^{h_i}.
\]
\end{lemma}
\begin{proof}
Let $S$ be standard of size $i\le t$, let $a\in\cA$ and $l=\abs{a\cap S}$. The
value of $A_0^\tp[S]_q$ at $a$ is the number of blocks containing
$a\cup S$, a set of size $t+i-l$, hence it is
$F(l)=\binom{n-t-i+l}{n-q}$. Expand $F(l)=\sum_{j=0}^ic_j\binom lj$. Here
$c_i$ is the $i$-th difference of $F$ at $0$, which by Pascal's rule is
$\binom{n-t-i}{n-q-i}=\binom{n-t-i}{q-t}$. Since
$\binom lj=\sum_{R\subset S,\abs R=j}[R]_t(a)$, we have
\[
 A_0^\tp A_0[S]_t=\binom{q-i}{t-i}\Bigl(\binom{n-t-i}{q-t}[S]_t
   +\sum_{R\subsetneq S}c_{\abs R}[R]_t\Bigr).
\]
The sets $R$ are standard. So $A_0^\tp A_0$ is triangular in the basis
of \cref{lem:basis}, with the stated diagonal.
\end{proof}

\section{Stability on the torus and the inverse matrix}\label{sec:stability}

The constants $c,C>0$ in this section depend only on $t$ and $q$ and may
change from line to line. We always take $n\ge2q$. For $\theta\in\bT$ let
$\norm\theta_\bT$ be the distance from $\theta$ to $0$, and for a vector let
$\norm y_\bT^2$ be the sum of the squares of these distances over the
coordinates. Two inequalities are used repeatedly. The first is
$\norm{y+y'}_\bT^2\le2\norm y_\bT^2+2\norm{y'}_\bT^2$. The second is
\begin{equation}\label{eq:cauchy}
 \sum_{B\in\cF}\norm{y_B}_\bT^2\le b\sum_{a}\#\{B\in\cF:B\supset a\}\,\norm{y_a}_\bT^2
 \qquad(\cF\subset\cB),
\end{equation}
which follows from the Cauchy--Schwarz inequality in each block.

\begin{proposition}\label[proposition]{prop:stability}
There are $c_*,c>0$ depending only on $t,q$ such that, under
\eqref{eq:host},
\begin{equation}\label{eq:stability}
 \sum_{B\in\cE}\norm{y_B}_\bT^2\ge c\,d\min_{\zeta\in\Gamma}\norm{y-\zeta}_\bT^2
 \qquad(y\in\bT^\cA).
\end{equation}
Consequently $cd\,I\preceq A^\tp A\preceq bd\,I$.
\end{proposition}
\begin{proof}
\emph{The complete host.} Let first $\cE=\cB$ and let $E$ be the left side.

\emph{Step 1: rounding.} For a ground set of $2q$ points the left side of \eqref{eq:stability} is a
continuous function whose zeros are the finitely many elements of the
kernel, and near each zero it is a positive definite quadratic form, by
\cref{lem:kernel}. By compactness, \eqref{eq:stability} holds on $2q$
points with a positive constant. Let $u_a$ be a multiple of $2\pi/h$ closest to
$y_a$. By the last part of \cref{lem:kernel}, $\norm{y-u}_\bT$ restricted to the
$t$-sets in a $2q$-set $U$ is at most the distance to the kernel for $U$.
Average over all $U$. A $t$-set lies in $U$ with probability
$\binom{2q}t/N$ and a block with probability $\binom{2q}q/M$. Thus
\begin{equation}\label{eq:rounding}
 \norm{y-u}_\bT^2\le C\frac NM E=\frac{Cb}{d}E .
\end{equation}
By \eqref{eq:cauchy} for $y-u$ we get
$\sum_B\norm{u_B}_\bT^2\le CE$. Call $B$ \emph{violated} if $u_B\ne0$ in $\bT$. As
$u_B$ is a multiple of $2\pi/h$, at most $CE$ blocks are violated.

\emph{Step 2: repair.} Fix a set $U$ of $2q$ points. A set
$S\subset[n]\setminus U$ with $s=\abs S\le t$ is \emph{good} if $U\cup S$ contains no
violated block. Subsets of good sets are good. We construct
$\zeta\in\Gamma$ such that
\begin{equation}\label{eq:repair}
 \zeta_a=u_a\quad\text{whenever }a\setminus U\text{ is good}.
\end{equation}
Start with $\zeta=0$ and treat the good sets by increasing size. Let $S$
be good of size $s$ and suppose that \eqref{eq:repair} holds when $a\setminus U$ is one of the sets already treated, in particular a proper subset
of $S$. For $B'\subset U$ with $\abs{B'}=q-s$, the block $S\cup B'$
satisfies $u_{S\cup B'}=0=\zeta_{S\cup B'}$. The $t$-sets in $S\cup B'$ on which $u$ and $\zeta$ may
differ are those containing $S$. So the function
$\rho(a')=u_{S\cup a'}-\zeta_{S\cup a'}$ on the $(t-s)$-subsets $a'$ of $U$ has sum
zero over the $(t-s)$-subsets of each $(q-s)$-subset of $U$. By
\cref{lem:kernel}, for the parameters $(t-s,q-s)$ on the $2q$ points of $U$,
\[
 \rho=\sum_R\theta_R[R]_{t-s},\qquad
 \binom{q-s-\abs R}{t-s-\abs R}\theta_R=0,\qquad R\subset U,\ \abs R\le t-s.
\]
Add $\sum_R\theta_R[S\cup R]_t$ to $\zeta$. By \cref{lem:kernel} for $(t,q)$, and since
$\abs{S\cup R}=s+\abs R$, the new $\zeta$ is in $\Gamma$. It agrees with $u$ on
the $t$-sets $S\cup a'$. Only coordinates $a$ with $a\setminus U\supset S$ have
changed, so no earlier agreement is lost.

\emph{Step 3: counting.} Choose $U$ and $a\in\cA$ uniformly and independently. Given
the size of $U\cup a$, which is at most $2q+t$, the set $U\cup a$ is uniform. Hence it
contains a violated block with probability at most
$\binom{2q+t}{q}CE/M$. If it does not, then $a\setminus U$ is good. So for some $U$ the
element $\zeta$ differs from $u$ in at most $CNE/M=CbE/d$ coordinates, and
$\norm{u-\zeta}_\bT^2\le CE/d$. With \eqref{eq:rounding} this proves
\eqref{eq:stability} for $\cE=\cB$, with some constant $c_0$ in place of $c$.

\emph{General hosts.} Under \eqref{eq:host} let $\zeta\in\Gamma$ be closest
to $y$. Passing from $\cB$ to $\cE$ removes
$\sum_{B\notin\cE}\norm{(y-\zeta)_B}_\bT^2\le bc_*d\norm{y-\zeta}_\bT^2$ from
the left side, by \eqref{eq:cauchy}. Take $c_*=c_0/(2b)$ and $c=c_0/2$.

For small real $y$ the closest element of $\Gamma$ is $0$, which gives the
lower bound for $A^\tp A$. The upper bound is the Cauchy--Schwarz inequality in
each block.
\end{proof}

By \eqref{eq:stability} the kernel of $A$ on $\bT^\cA$ is $\Gamma$ for each host as in
\eqref{eq:host}.

\subsection{An inverse with bounded line sums}
For a matrix, the \emph{line sums} are the sums of the absolute values of
the entries in each row and in each column. A bound for all line sums
bounds the norms on $\ell^1$, $\ell^2$ and $\ell^\infty$.

\begin{lemma}\label[lemma]{lem:inverse}
Let $1\le m\le\Lambda$ and let $W=(W_{aj,a'j'})$ be a real symmetric matrix with
rows and columns indexed by $\cA\times\{1,\dots,m\}$ such that
\begin{equation}\label{eq:decay}
 W\succeq\Lambda^{-1}I,\qquad
 \abs{W_{aj,a'j'}}\le\Lambda\,n^{-\abs{a'\setminus a}} .
\end{equation}
Then the line sums of $W$ and $W^{-1}$ are at most $C\Lambda^C$.
\end{lemma}
\begin{proof}
For given $a$ there are $O(n^l)$ sets $a'\in\cA$ with $\abs{a'\setminus a}=l$, which gives the claim
for $W$. Let $W\mathbf u=\mathbf f$ with $\abs{\mathbf f_{aj}}\le1$ for all $a,j$. For a set $T\subset[n]$ of size $s\le t$ let $I_T$ be the set of pairs
$(a,j)$ with $a\supset T$. We show by induction on $s$ that
\begin{equation}\label{eq:star}
 \norm{\mathbf u|_{I_T}}_2\le C\Lambda^Cn^{(t-s)/2}.
\end{equation}
For $s=0$ this is the spectral bound, since
$\norm{\mathbf f}_2\le(mN)^{1/2}$. Let $s\ge1$. The indices $(a',j')$ not in $I_T$ are
divided according to $R=a'\cap T\subsetneq T$. Let $I_{T,R}$ be the set of indices with a given
$R$. The equations in the rows $I_T$ are
\[
 W_{I_T,I_T}\,\mathbf u|_{I_T}=\mathbf f|_{I_T}
   -\sum_{R\subsetneq T}W_{I_T,I_{T,R}}\,\mathbf u|_{I_{T,R}} .
\]
The row sums of absolute values in the block $W_{I_T,I_{T,R}}$ are at most $C\Lambda^C$. Fix a
column $(a',j')$ in it. If $a\supset T$ and $\abs{a\setminus a'}=l$, then
$a\setminus a'\supset T\setminus R$, so $l\ge s-\abs R$ and there are $O(n^{l-s+\abs R})$
choices for $a$. Hence the column sums are at most $C\Lambda^Cn^{-(s-\abs R)}$. The
$\ell^2$ norm of the block is at most the square root of the product of the
two bounds, $C\Lambda^Cn^{-(s-\abs R)/2}$. By induction
\[
 \norm{\mathbf u|_{I_{T,R}}}_2\le\norm{\mathbf u|_{I_R}}_2\le C\Lambda^Cn^{(t-\abs R)/2}.
\]
So every term on the right of the system has norm at most $C\Lambda^Cn^{(t-s)/2}$. The
principal block $W_{I_T,I_T}$ is at least $\Lambda^{-1}I$, and
\eqref{eq:star} follows.

For $s=t$, \eqref{eq:star} bounds every $\abs{\mathbf u_{aj}}$ by $C\Lambda^C$. This
bounds the row sums of $W^{-1}$, and $W^{-1}$ is symmetric.
\end{proof}

\begin{corollary}\label[corollary]{cor:plain}
Under \eqref{eq:host} let $0<\rho\le1$ and let $(v_B)_{B\in\cE}$ satisfy $e^{-1}\rho\le v_B\le e\rho$.
For $n\ge n_0(t,q)$ the line sums of $(A^\tp\diag(v_B)A)^{-1}$ are at most $C/(\rho d)$.
\end{corollary}
\begin{proof}
The matrix $W=A^\tp\diag(v_B)A/(\rho d)$ is at least $ce^{-1}I$ by
\cref{prop:stability}. Its entry at $(a,a')$ is at most $e/d$ times the number
of blocks containing $a\cup a'$. This number is at most $n^{q-t-l}$ for $l=\abs{a'\setminus a}\le q-t$ and zero for
larger $l$, and $d\ge cn^{q-t}$. Apply \cref{lem:inverse} with $m=1$.
\end{proof}

\section{A change of variables near the origin}\label{sec:expansion}

From here to the end of \cref{sec:outside} we prove \cref{thm:general}. We fix
\begin{equation}\label{eq:J}
 J=\left\lceil\frac{4(P+q+t+4)}{\alpha}\right\rceil,\qquad J'=2J,\qquad
 r=g^{-1/4}.
\end{equation}
Constants $c,C>0$ now depend only on $t,q,\alpha,P$. We write $\pL$ for a quantity of
absolute value at most $CL^C$. The constants differ from one occurrence to the next,
but their number is bounded in terms of $t,q,\alpha,P$. Therefore we can choose
$\delta>0$ at the end, depending on the same parameters, so that for $L\le n^\delta$ and $n\ge n_0$
\begin{equation}\label{eq:absorb}
 \text{every factor $\pL$ that occurs is at most }n^{\alpha/32}.
\end{equation}
Note that $n^\alpha\le g\le d\le n^{q-t}$ and $D\le Ln^t$.

\subsection{Scaling the colours}
Let $s_j=\sqrt{w_j/w}\ge1$ and $S=\diag(s_1,\dots,s_m)$. We use the same letter for the matrix
acting in this way on the $m$ coordinates at every $a\in\cA$. Put
\[
 \varphi_B(u)=\E\exp\bigl(\ii(X_B-\E X_B)^\tp S^{-1}u\bigr)\quad(u\in\C^m),\qquad
 H_*=\frac1gS^{-1}\cQ S^{-1},\qquad \Sigma=H_*^{-1}.
\]
\begin{lemma}\label[lemma]{lem:hstar}
We have $cL^{-2}I\preceq H_*\preceq bL\,I$. The line sums of $H_*$ and $\Sigma$ are
$\pL$.
\end{lemma}
\begin{proof}
For $u\in\R^m$, $u^\tp S^{-1}V_BS^{-1}u$ is the variance of the variable that
takes the value $u_j/s_j$ with probability $p_{Bj}$ and $0$ with probability
$p_{B0}$. It lies between $p_{B0}\sum_{j\ge1}p_{Bj}u_j^2/s_j^2$ and
$\sum_{j\ge1}p_{Bj}u_j^2/s_j^2$. Since $p_{Bj}/s_j^2=w\,p_{Bj}/w_j$ we get
\begin{equation}\label{eq:varbounds}
 wL^{-2}I\preceq S^{-1}V_BS^{-1}\preceq wL\,I .
\end{equation}
Sum over $B$ and use $cdI\preceq A^\tp A\preceq bdI$ for each colour. This gives the
first claim. The entry of $H_*$ at $(aj,a'j')$ is at most
$wL/g=L/d$ times the number of blocks containing $a\cup a'$, hence at most
$CLn^{-\abs{a'\setminus a}}$. Apply \cref{lem:inverse} with $\Lambda=CL^2$.
\end{proof}

\begin{lemma}\label[lemma]{lem:phi}
There is an absolute constant $c_0\in(0,1)$ such that for $u\in\C^m$ with $\norm u_\infty\le c_0$ the
logarithm $\log\varphi_B$ is well defined and holomorphic, vanishes at $0$, and
satisfies
\begin{equation}\label{eq:phi}
 \abs{\log\varphi_B(u)}\le CwL^2\norm u_\infty^2,\qquad
 \norm{\nabla\log\varphi_B(u)}_1\le CwL^2\norm u_\infty .
\end{equation}
For each $l\ge2$ the sum of the absolute values of the coefficients of its
homogeneous part of degree $l$, which is $f_{B,l}(S^{-1}u)$, is at most $C_lwL^2$.
\end{lemma}
\begin{proof}
Let $Z=S^{-1}(X_B-\E X_B)$. As $\norm{S^{-1}X_B}_1\le1$ we have $\norm Z_1\le2$,
and
\[
 \E\norm Z_1^2\le4\E\norm{S^{-1}X_B}_1^2=4\sum_{j\ge1}\frac{p_{Bj}}{s_j^2}\le4mwL\le4wL^2 .
\]
Since $\E Z=0$, $\abs{\varphi_B(u)-1}\le\E\abs{Z^\tp u}^2e^{\abs{Z^\tp u}}$ and
$\norm{\nabla\varphi_B(u)}_1\le\E\norm Z_1\abs{Z^\tp u}e^{\abs{Z^\tp u}}$. With $\norm Z_1\le2$
the first bound is at most $1/2$ for small $c_0$, and \eqref{eq:phi} follows. For the last claim expand
$\log(1+\sum_{k\ge2}\ii^k\E(Z^\tp u)^k/k!)$. The sum of the absolute values of the coefficients of
$\E(Z^\tp u)^k$ is at most $\E\norm Z_1^k\le2^{k-2}\E\norm Z_1^2$. In each product keep this
bound for one factor and use $\norm Z_1\le2$ in the others.
\end{proof}

\subsection{Controlled polynomials}\label{ss:controlled}
We use polynomials in the $D$ variables $x_{aj}$, denoted here $x_1,\dots,x_D$, with
complex coefficients and degree bounded in terms of $J$. For such a polynomial let $\lone f$ be the sum
of the absolute values of its coefficients. Then $\lone{ff'}\le\lone f\lone{f'}$, and
$\sum_i\lone{\partial_if}\le(\deg f)\lone f$.
We call a polynomial $f$ \emph{controlled} if
\begin{equation}\label{eq:scalar}
 \lone f\le D\pL,\qquad \max_i\lone{\partial_if}\le\pL,
\end{equation}
and a polynomial map $v=(v_1,\dots,v_D)$ \emph{controlled} if
\begin{equation}\label{eq:field}
 \max_i\lone{v_i}\le\pL,\qquad \max_i\sum_k\lone{\partial_iv_k}\le\pL .
\end{equation}
The identity map $x$ is controlled. Let $\partial v=(\partial_iv_k)_{k,i}$ be the
Jacobian matrix. Replacing each entry by its $\lone\cdot$ norm gives, for
controlled $v$, a matrix with line sums $\pL$: the column sums by
definition and the row sums by the remark on degrees. Similarly, for
each $i$ the sum of the norms of \emph{all} entries of
$\partial_i(\partial v)$ is $\pL$.

\begin{lemma}\label[lemma]{lem:rules}
Let $f$ be a controlled polynomial, $v,v'$ controlled maps, and $W$ a matrix
with line sums $\pL$.
\begin{enumerate}
\item $\nabla f$ and $Wv$ are controlled maps, and $v^\tp Wv'$ is a controlled polynomial.
\item $f\circ v$ is a controlled polynomial and $v'\circ v$ a controlled map.
\item The trace of a product of a bounded number of Jacobian matrices of controlled
maps is a controlled polynomial.
\item If $W$ is constant, then $\cL f=\sum_{i,k}W_{ik}\partial_i\partial_kf$ is controlled.
\item The polynomials
$F_l(x)=g^{-1}\sum_{B\in\cE}f_{B,l+2}(S^{-1}x_B)$, $1\le l\le J'$, are controlled.
\end{enumerate}
Sums of a bounded number of controlled objects are controlled.
\end{lemma}
\begin{proof}
(1) For $\nabla f$ the second condition is $\sum_k\lone{\partial_i\partial_kf}\le(\deg f)\lone{\partial_if}$.
For $Wv$ use the row sums of $W$ for the first condition and its column sums for the
second. For $v^\tp Wv'$ we have $\lone{v^\tp Wv'}\le\sum_k\lone{v_k}\lone{(Wv')_k}\le D\pL$, and
$\partial_i$ falls on one of the two controlled maps $v$ and $Wv'$, while the other one is
bounded coordinatewise, so $\lone{\partial_i(v^\tp Wv')}\le\pL$.

(2) The norms of the coordinates of $v$ are $\pL$ and degrees are bounded,
so $\lone{f\circ v}\le D\pL$ and $\lone{(\partial_kf)\circ v}\le\pL$. By the chain
rule $\lone{\partial_i(f\circ v)}\le\sum_k\lone{(\partial_kf)\circ v}\lone{\partial_iv_k}\le\pL$.
Similarly
$\sum_l\lone{\partial_i(v'_l\circ v)}\le\sum_k\lone{\partial_iv_k}\sum_l\lone{(\partial_kv'_l)\circ v}\le\pL$.

(3) Products of matrices with line sums $\pL$ have the same property, and the
trace has $D$ terms. In the derivative $\partial_i$ of the trace bring the differentiated
factor to the front by cyclicity. The sum of the norms of all its entries
is $\pL$ and the entries of the rest have norms $\pL$.

(4) We have $\lone{\cL f}\le\max\abs{W_{ik}}\,(\deg f)^2\lone f$. The same holds for
$\partial_if$, and $\cL$ commutes with $\partial_i$.

(5) By \cref{lem:phi} and $x_B=\sum_{a\subset B}x_a$ we get $\lone{F_l}\le g^{-1}MCwL^2=CNL^2/b$, because
$M/g=N/(bw)$. Only the at most $d$ blocks containing $a$ contribute to
a derivative in a variable $x_{aj}$, so its norm is at most $g^{-1}dCwL^2=CL^2$.
\end{proof}

The rules also hold for polynomials in $x$ and an additional
parameter $z$, of bounded degree in $z$, when $\lone\cdot$ includes the powers of $z$ and no derivative in $z$ is taken.

\subsection{Removing the corrections}
We work with power series in $z$ whose coefficients are polynomials in
$x$. For such a map $T=x+O(z)$, $\log\det\partial T$ means
$\sum_{k\ge1}\frac{(-1)^{k+1}}k\tr(\partial T-I)^k$.

\begin{proposition}\label[proposition]{prop:formal}
There are controlled maps $v_1,\dots,v_{J'}$ with $\deg v_j\le j+1$, and numbers
$a_1,\dots,a_{J'}$, such that $T_z(x)=x+\sum_{j=1}^{J'}z^jv_j(x)$ satisfies
\begin{equation}\label{eq:formal}
 -\tfrac12T_z^\tp H_*T_z+\sum_{j=1}^{J'}z^jF_j(T_z)+\log\det\partial T_z
 =-\tfrac12x^\tp H_*x+\sum_{j=1}^{J'}a_jz^j\pmod{z^{J'+1}} .
\end{equation}
Moreover $a_j=0$ for odd $j$, $a_{2j}=g^j\gamma_j\in\R$, and $\abs{a_j}\le D\pL$.
\end{proposition}
\begin{proof}
Suppose $v_1,\dots,v_{j-1}$ have been found so that \eqref{eq:formal} holds modulo $z^j$.
Let $P_j$ be the coefficient of $z^j$ on the left when $v_j=0$.
By \cref{lem:rules} it is controlled. Its degree is at most $j+2$, because in every term
each factor $z^k$ raises the degree in $x$ by at most $k$ above that of $x^\tp H_*x$, and $\partial v_k$ has degree
at most $k$. Adding $z^jv_j$ changes this
coefficient by $-x^\tp H_*v_j+\dv v_j$. Set $v_j=\Sigma\nabla h_j$ and
$\cL=\sum_{i,k}\Sigma_{ik}\partial_i\partial_k$. The change is $-(x\cdot\nabla-\cL)h_j$, and we must solve
\begin{equation}\label{eq:homological}
 (x\cdot\nabla-\cL)h_j=P_j-a_j .
\end{equation}
Treat the degrees $l=j+2,\dots,1$ in this order. At each step add to $h_j$ the
homogeneous part of degree $l$ of the current right side divided by $l$. On it
$x\cdot\nabla$ acts as multiplication by $l$, and $\cL$ produces a term of degree $l-2$,
which is added to the right side. By \cref{lem:rules}(4) and \cref{lem:hstar} everything stays controlled. What
remains at the end is a constant, and this is $a_j$, with $\abs{a_j}\le D\pL$. So $h_j$ is controlled of degree at most $j+2$, and
$v_j=\Sigma\nabla h_j$ is controlled of degree at most $j+1$.

\emph{Parity.} The coefficients of $F_j$ lie in $\ii^j\R$ and $F_j$ has the parity of $j$ in
$x$. By induction, the same is true of $P_j$ and $h_j$, while $v_j$ has parity
$j+1$ and coefficients in $\ii^j\R$. So the constant $a_j$ is zero for odd $j$ and real for even $j$.

\emph{Identification of $a_j$.} Let
\[
 R_z(x)=\exp\Bigl(-\frac12x^\tp H_*x+\sum_{j=1}^{J'}z^jF_j(x)\Bigr),
\]
understood as $\exp(-\frac12x^\tp H_*x)$ times a power series in $z$ with polynomial coefficients. The integral over $\R^D$ is defined coefficient by
coefficient. We claim that
\begin{equation}\label{eq:invariance}
 \int R_z(T_z(x))\det\partial T_z(x)\,dx=\int R_z(x)\,dx .
\end{equation}
Let $Y_s=x+s(T_z-x)$ and let $\operatorname{adj}$ denote the adjugate matrix. Since the divergence of each column of
$\operatorname{adj}(\partial Y_s)$ vanishes (Piola's identity), we have
\[
 \partial_s\bigl(R_z(Y_s)\det\partial Y_s\bigr)
 =\dv_x\bigl(R_z(Y_s)\operatorname{adj}(\partial Y_s)\,\partial_sY_s\bigr).
\]
The coefficients of the field on the right are polynomials times a Gaussian, so
their divergences have integral zero. Integrate over $s\in[0,1]$ to get \eqref{eq:invariance}.

By \eqref{eq:formal} the left side of \eqref{eq:invariance} is
$\exp(\sum a_jz^j)\int\exp(-\frac12x^\tp H_*x)\,dx$ modulo $z^{J'+1}$. Hence
\[
 \sum_{j=1}^{J'}a_jz^j=\log\E\exp\Bigl(\sum_{j=1}^{J'}z^jF_j(G_*)\Bigr)\pmod{z^{J'+1}},
\]
where $G_*$ is a centred Gaussian vector with covariance $\Sigma$. If $G$ is as in
\eqref{eq:gammageneral}, we may take $G_*=\sqrt g\,SG$, because $g S\cQ^{-1}S=\Sigma$. Then
\[
 F_j(G_*)=g^{-1}\sum_Bf_{B,j+2}(\sqrt g\,G_B)=g^{j/2}\sum_Bf_{B,j+2}(G_B).
\]
Thus $a_j$ is $g^{j/2}$ times the coefficient of $z^j$ in \eqref{eq:gammageneral}.
\end{proof}

In particular $\abs{\gamma_j}\le D\pL g^{-j}$ for $j\le J$, as claimed in \cref{thm:general}. We set
\begin{equation}\label{eq:Cstar}
 C_*=\sum_{j=1}^{J}\gamma_j=\sum_{j=1}^{J'}a_jg^{-j/2}\in\R .
\end{equation}

\subsection{The error in the true integrand}
We now put $x=\sqrt g\,y$ and $z=g^{-1/2}$. Let
\begin{equation}\label{eq:Delta}
 \Delta(y)=g^{-1/2}T_{g^{-1/2}}(\sqrt g\,y)-y=\sum_{j=1}^{J'}g^{-(j+1)/2}v_j(\sqrt g\,y).
\end{equation}
It is a polynomial map from $\R^D$ to $\C^D$.

\begin{proposition}\label[proposition]{prop:analytic}
For large $n$ and for all $y\in\R^D$ with $\norm y_\infty\le r$,
\begin{equation}\label{eq:analytic}
 \sum_{B\in\cE}\log\varphi_B\bigl((y+\Delta(y))_B\bigr)+\log\det(I+\partial\Delta(y))
 =-\tfrac g2y^\tp H_*y+C_*+O(n^{-P-1}).
\end{equation}
\end{proposition}
\begin{proof}
For fixed $x=\sqrt g\,y$ consider the function
\[
 \Psi(z)=\frac1{gz^2}\sum_{B\in\cE}\log\varphi_B\bigl(zT_z(x)_B\bigr)+\log\det\partial T_z(x).
\]
Its value at $z=g^{-1/2}$ is the left side of \eqref{eq:analytic}. Since
$\frac1{gz^2}\sum_Bf_{B,l+2}(zS^{-1}x_B)=z^lF_l(x)$ for $l\ge1$, and this is
$-\frac12x^\tp H_*x$ for $l=0$, the Taylor coefficients of $\Psi$ at $0$ up to order $J'$ are those of the left side of
\eqref{eq:formal}.

Let $X=1+\norm x_\infty$ and consider the disc $\abs z\le\varrho$ with
$\varrho=1/(C_1L^{C_1}X)$. By \eqref{eq:field} and the degrees of the $v_j$,
we have $\norm{z^jv_j(x)}_\infty\le\varrho^j\pL X^{j+1}$, and the line sums of
$z^j\partial v_j(x)$ are at most $\varrho^j\pL X^j$. So for $C_1$ large
enough and $\abs z\le\varrho$,
\[
 \norm{T_z(x)}_\infty\le2X,\qquad \text{the line sums of }\partial T_z(x)-I\text{ are at most }\tfrac12,
 \qquad \norm{zT_z(x)_B}_\infty\le c_0 .
\]
Hence $\Psi$ is holomorphic in the disc, where the trace series for the determinant is bounded by $CD$. By
\eqref{eq:phi} the first part of $\Psi$ on the circle $\abs z=\varrho$ is at most
\[
 \frac{M}{g\varrho^2}\,CwL^2(2b\varrho X)^2\le CNL^2X^2 .
\]
By the maximum principle $\abs\Psi\le D\pL X^2$ in the disc. Now
$g^{-1/2}X\le g^{-1/2}+r\le2r$, so $g^{-1/2}/\varrho\le\pL r\le\frac12$ for large $n$. Cauchy's
estimates bound the difference between $\Psi(g^{-1/2})$ and its Taylor
polynomial of degree $J'$ by
\[
 D\pL X^2r^{J'+1}\le\pL\,n^t\cdot4g^{1/2}\cdot n^{-\alpha J'/4}
 \le\pL\,n^{t+q}\,n^{-2(P+q+t+4)}\le n^{-P-1}.
\]
We used \eqref{eq:J} and $X\le1+\sqrt g\,r\le2g^{1/4}$. The Taylor polynomial at $z=g^{-1/2}$ is
$-\frac g2y^\tp H_*y+C_*$ by \eqref{eq:formal}.
\end{proof}

\begin{lemma}\label[lemma]{lem:Delta}
Let $C_2$ be a constant. For $y\in\R^D$ with $\norm y_\infty\le C_2r$,
\begin{align}
 &\norm{\Delta(y)}_\infty\le\pL r^2,\qquad
  \text{the line sums of }\partial\Delta(y)\text{ are at most }\pL r,\label{eq:Delta1}\\
 &\max_i\sum_{k,l}\abs{\partial_i\partial_k\Delta_l(y)}\le\pL. \label{eq:Delta2}
\end{align}
The exponents in $\pL$ depend on $C_2$, $t,q,\alpha,P$ only.
\end{lemma}
\begin{proof}
A monomial of degree $h\le j+1$ in $v_j$ contributes to $\Delta$ with the
factor $g^{-(j+1-h)/2}$. After $k$ derivatives, $k\le2$, it is at most its
coefficient times $C(g^{-1/2}+C_2r)^{j+1-k}$. As $j\ge1$, this is
$O(r^{2-k})$. Sum with \eqref{eq:field}, and for \eqref{eq:Delta2} use the
bound on the sum of all entries of $\partial_i(\partial v_j)$.
\end{proof}

\section{A deformation of the whole torus}\label{sec:contour}

\subsection{Fourier inversion}
We integrate over the torus $\bT_S$, the product over $a\in\cA$ and $1\le j\le m$ of the
circles $\R/2\pi s_j\Z$, with Lebesgue measure. For points of this torus, and also for
the torus with the $m$ coordinates of a single block, let $\norm\cdot_S$ be the Euclidean norm of
the representative with coordinates in $(-\pi s_j,\pi s_j]$. Let
$\Gamma_S=\{(s_j\zeta_{aj}):(\zeta_{aj})_a\in\Gamma\text{ for each }j\}$. It has $K^m$ elements. Put
\[
 I(\theta)=\prod_{B\in\cE}\varphi_B(\theta_B).
\]
Each factor is an entire function of $\theta\in\C^D$. In the product, the centring terms combine to
$\exp(-\ii\sum_{a,j}k_{aj}\theta_{aj}/s_j)$ by \eqref{eq:margins}. As the $k_{aj}$ are integers, $I$ has the periods of
$\bT_S$. It is also invariant under translation by $\Gamma_S$: for $\zeta\in\Gamma$ we have
$\zeta_B=0$ in $\bT$ for all $B$, and for the generators \eqref{eq:generators} of $\Gamma$ the
centring term is $\exp(-\ii\theta\sum_{a\supset S}k_{aj})=1$ by \eqref{eq:arith}.

Fourier inversion for integer vectors and the substitution $\theta=S\theta'$
show that the probability in \cref{thm:general} is
\begin{equation}\label{eq:inversion}
 \frac1{(2\pi)^D\det S}\int_{\bT_S}I(\theta)\,d\theta .
\end{equation}
Here $S$ acts on $\R^D$. Let
\[
 Z=\int_{\R^D}e^{-\frac g2y^\tp H_*y}\,dy=\frac{(2\pi)^{D/2}}{\sqrt{\det(gH_*)}}
  =\frac{(2\pi)^{D/2}\det S}{\sqrt{\det\cQ}} .
\]
\Cref{thm:general} is therefore equivalent to
\begin{equation}\label{eq:target}
 \int_{\bT_S}I(\theta)\,d\theta=K^me^{C_*}Z\,\bigl(1+O(n^{-P})\bigr).
\end{equation}

\subsection{The deformation}
Choose for each $j$ a smooth odd function $\chi_j:\R/2\pi s_j\Z\to\R$ that is the
identity on $[-br,br]$, vanishes outside $[-2br,2br]$, and satisfies
$\abs{\chi_j}\le2br$ and $\abs{\chi_j'}\le C$. We let $\chi$ act coordinatewise on the variables
$(\theta_B)_{B\in\cE}$. Let
\begin{equation}\label{eq:retraction}
 A^+=(A^\tp A)^{-1}A^\tp,\qquad W(\theta)=A^+\chi(A\theta)\in\R^D,\qquad
 Y(\theta)=\theta+\Delta(W(\theta))\qquad(\theta\in\bT_S).
\end{equation}
The matrices $A,A^+$ act in each colour separately.

\begin{lemma}\label[lemma]{lem:retraction}
The row sums of absolute values in $A^+$ are $O(1)$ and its column sums are $O(1/d)$. The map $W$ is invariant
under $\Gamma_S$, $\norm{W}_\infty\le Cr$, and the line sums of $\partial W$
are $O(1)$. If $\theta=\zeta+y$ with $\zeta\in\Gamma_S$ and $\norm y_\infty\le r$, then
$W(\theta)=y$ and $\partial W(\theta)=I$.
\end{lemma}
\begin{proof}
By \cref{cor:plain} with $\rho=v_B=1$ the line sums of $(A^\tp A)^{-1}$ are $O(1/d)$, and
$A^\tp$ has row sums at most $d$ and column sums $b$. This proves the first
claim, and the bounds for $W$ and $\partial W=A^+\diag(\chi')A$ follow. The invariance holds
because $A\zeta=0$ for $\zeta\in\Gamma_S$. In the last statement the entries of
$A\theta=Ay$ are at most $br$ in absolute value, so
$\chi(A\theta)=Ay$, $\chi'=1$, and $A^+A=I$.
\end{proof}

The maps $\theta+s\Delta(W(\theta))$, $0\le s\le1$, form a smooth homotopy from $\bT_S$ to
$Y(\bT_S)$ in the quotient of $\C^D$ by the real periods. The form
$I(z)\,dz_1\wedge\dots\wedge dz_D$ is holomorphic of top degree, hence closed,
and it is well defined on this quotient. Stokes' theorem on
$\bT_S\times[0,1]$ gives
\begin{equation}\label{eq:stokes}
 \int_{\bT_S}I(\theta)\,d\theta=\int_{\bT_S}\cJ(\theta)\,d\theta,\qquad
 \cJ(\theta)=I(Y(\theta))\det\partial Y(\theta).
\end{equation}
No injectivity of $Y$ is needed. The function $\cJ$ is invariant under $\Gamma_S$. By
\cref{lem:Delta,lem:retraction} the line sums of $\partial Y-I$ are
$\pL r$, hence at most $1/2$ for large $n$.

\subsection{The main contribution}
Let $Q_\zeta$ be the set of points $\zeta+y$ with $\norm y_\infty\le r$, for $\zeta\in\Gamma_S$. Distinct
elements of $\Gamma_S$ differ by at least $2\pi/h$ in some coordinate, so these
$K^m$ boxes are disjoint for large $n$. On $Q_\zeta$ we have $\cJ(\theta)=I(y+\Delta(y))\det(I+\partial\Delta(y))$, and
\cref{prop:analytic} gives
\begin{equation}\label{eq:central}
 \cJ(\zeta+y)=\exp\Bigl(-\frac g2y^\tp H_*y+C_*+O(n^{-P-1})\Bigr)
 \qquad(\norm y_\infty\le r).
\end{equation}
Under the Gaussian law with density proportional to $e^{-\frac g2y^\tp H_*y}$ each coordinate has
variance at most $CL^2/g$, by \cref{lem:hstar}. So the mass outside
$\norm y_\infty\le r$ is at most $2D\exp(-cgr^2/L^2)=2D\exp(-cg^{1/2}/L^2)$,
which is $O(n^{-P-1})$ by \eqref{eq:absorb}. Therefore
\begin{equation}\label{eq:boxes}
 \int_{Q_\zeta}\cJ(\theta)\,d\theta=e^{C_*}Z\bigl(1+O(n^{-P-1})\bigr)
 \qquad(\zeta\in\Gamma_S).
\end{equation}
It remains to bound the integral of $\abs\cJ$ outside the boxes by
$O(n^{-P-1})K^me^{C_*}Z$. The factor $e^{C_*}$ may be as small as about
$\exp(-n^{t-\alpha})$, so a bound relative to $e^{C_*}$ is essential.

\section{Outside the boxes}\label{sec:outside}

\subsection{Enlarging a set of bad coordinates}
The next lemma concerns $t$-sets only. It is applied with a set $F$ of $t$-sets that carry a large
coordinate.

\begin{lemma}\label[lemma]{lem:enlarge}
There is $C=C(t,q)$ such that for $n$ large, $0<\eta<1$ and $F\subset\cA$ there is a set $F^+$ with $F\subset F^+\subset\cA$,
determined by $F$ and $\eta$, such that
\begin{enumerate}
\item $\abs{F^+}\le C\eta^{-t}\abs F$;
\item for $a\notin F^+$, the number $z_a$ of blocks $B\in\cE$ that contain
$a$ and some element of $F^+$ is at most $\eta d$;
\item $\sum_{a\notin F^+}z_a\le bd\,\abs{F^+}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $U\subset[n]$ with $\abs U\le t$ let $f_U$ be the proportion of elements of $F$ among the
$t$-sets containing $U$. Let $c_1\in(0,1)$ be a small constant, and put
$\tau_i=(c_1\eta)^{t-i}$. Call $U$, of size $i$, \emph{marked} if $f_U\ge\tau_i$. Let
$F^+$ be the set of $t$-sets that contain a marked set. The marked sets of
size $t$ are the elements of $F$, so $F\subset F^+$.

For (1), the number of $t$-sets above marked sets of size $i$ is at most
$\tau_i^{-1}\sum_{\abs U=i}\#\{a\in F:a\supset U\}=\tau_i^{-1}\binom ti\abs F$.

For (2), let $a\notin F^+$ and let $B$ be uniform among the $d$ blocks of $\cB$ containing
$a$. If $B$ contains an element of $F^+$, it contains a marked set $U$. Put
$U_0=U\cap a$ and $i=\abs{U_0}$. No subset of $a$ is marked, so
$j:=\abs U>i$ and $f_{U_0}<\tau_i$. Consider a fixed $U_0\subset a$ of size $i$, and a
set $U_1$ of $j-i$ points of $B\setminus a$ in fixed positions when the points of
$B\setminus a$ are listed in random order. Then $U_1$ is uniform
among the $(j-i)$-subsets of $[n]\setminus a$. For a uniform
$(j-i)$-subset of $[n]\setminus U_0$ the average of $f_{U_0\cup U_1}$ is
exactly $f_{U_0}$, and the probability that it avoids $a$ is at least
$1/2$ for large $n$. Hence $\E f_{U_0\cup U_1}\le2f_{U_0}\le2\tau_i$ and
$\Prob(f_{U_0\cup U_1}\ge\tau_j)\le2\tau_i/\tau_j\le2c_1\eta$. The number of choices of
$U_0$, $j$ and positions is bounded in terms of $t,q$. For small $c_1$ the sum is at most
$\eta$.

For (3), at most $d\abs{F^+}$ blocks contain an element of $F^+$, and each
contains $b$ of the sets $a$.
\end{proof}

\subsection{A pointwise comparison}
We use the lemma with $\eta=c_2L^{-C_2}$, where $c_2,C_2$ depend only on $t,q,\alpha,P$ and are
chosen in \cref{ss:integration}. Until then the constants in
$\pL$ may depend on them, with the exception of $C_3$ below.

Let $\theta\in\bT_S$ lie outside all the boxes. Let $\zeta\in\Gamma_S$ be closest to
$\theta$ for $\norm\cdot_S$ (ties are broken by a fixed order on $\Gamma_S$), and let $y$ be the representative of
$\theta-\zeta$ with coordinates in $(-\pi s_j,\pi s_j]$. Then $\cJ(\theta)=\cJ(y)$. Put
\begin{equation}\label{eq:F}
\begin{gathered}
 F=\{a:\max_j\abs{y_{aj}}>r\},\quad\mathsf B=F^+,\quad
 \mathsf G=\cA\setminus\mathsf B,\\
 y^0=y\,\ind_{\mathsf G},\quad u=y\,\ind_{\mathsf B}.
\end{gathered}
\end{equation}
Since $\theta$ is in no box, $F\ne\varnothing$. All coordinates of $y^0$ are at most $r$ in absolute value.
A block is called \emph{touched} if it contains an element of $\mathsf B$. At most
$d\abs{\mathsf B}$ blocks are touched.

\begin{lemma}\label[lemma]{lem:energy}
For large $n$,
$\displaystyle\sum_{B\text{ touched}}\norm{u_B}_S^2\ge cd\norm u_2^2$, and
$\norm u_2^2\ge r^2\abs F$.
\end{lemma}
\begin{proof}
The second claim holds because $F\subset\mathsf B$. For the first, let $\kappa\in\Gamma_S$, represented by its
principal representative. On $\mathsf B$ we have $u=y$. On
$\mathsf G$ we have $u=0$ and $\abs{y_{aj}}\le r$, and a nonzero $\kappa_{aj}$ satisfies
$\abs{\kappa_{aj}}\ge2\pi/h$, whence
$(\abs{y_{aj}}+\abs{\kappa_{aj}})^2\le(1+Cr)\kappa_{aj}^2$. By the choice of $\zeta$,
\[
 \norm u_2^2+\norm{y^0}_2^2=\norm y_2^2\le\norm{y-\kappa}_S^2
 \le(1+Cr)\norm{u-\kappa}_S^2+\norm{y^0}_2^2 .
\]
So $\norm{u-\kappa}_S^2\ge\frac12\norm u_2^2$ for all $\kappa\in\Gamma_S$. Apply
\cref{prop:stability} in each colour $j$, after dividing by $s_j$. Blocks that are not touched have $u_B=0$.
\end{proof}

\begin{lemma}\label[lemma]{lem:local}
Let $\mathbf h=\Delta(W(y))$ and $\mathbf h^0=\Delta(y^0)$. Then
$W(y^0)=y^0$,
\begin{align}
 &\norm{W(y)-y^0}_1\le Cmr\abs{\mathsf B},\qquad
 \norm{\mathbf h-\mathbf h^0}_1\le\pL r^2\abs{\mathsf B},\label{eq:local1}\\
 &\log\abs{\det\partial Y(y)}\le\log\abs{\det\partial Y(y^0)}+\pL r\abs{\mathsf B}.\label{eq:local2}
\end{align}
\end{lemma}
\begin{proof}
The first statement is in \cref{lem:retraction}. We have $W(y)-y^0=A^+(\chi(Ay)-Ay^0)$. If $B$ is not touched, then $y_B=y^0_B$ has coordinates at most $br$, so $\chi(y_B)=y^0_B$. If $B$ is touched, each of the $m$ coordinates of $\chi(y_B)-y^0_B$ is at
most $3br$. Since the column sums of $A^+$ are $O(1/d)$, the first bound follows. In the same way,
\[
 \partial W(y)-I=A^+(\diag(\chi'(Ay))-I)A
\]
has nonzero contributions only from the touched blocks, and the sum of the absolute values of all its entries is at most
$Cm\abs{\mathsf B}$.

The segment from $y^0$ to $W(y)$ lies in the region $\norm\cdot_\infty\le C_2'r$ for a constant $C_2'$, where
\cref{lem:Delta} applies. The column sums in \eqref{eq:Delta1} give the second bound in
\eqref{eq:local1}. Write
\[
 \partial Y(y)-\partial Y(y^0)=\partial\Delta(W(y))\,(\partial W(y)-I)
   +\bigl(\partial\Delta(W(y))-\partial\Delta(y^0)\bigr).
\]
The sum of the absolute values of all entries is at most $\pL r\abs{\mathsf B}$: use
\eqref{eq:Delta1} for the first term, and \eqref{eq:Delta2} together with
$\norm{W(y)-y^0}_1\le Cmr\abs{\mathsf B}$ for the second. On the segment between the matrices $\partial Y(y^0)$ and $\partial Y(y)$, the line sums
of the difference to $I$ are at most $1/2$. Hence the inverse matrices have entries of absolute value
at most $2$, and the derivative of $\log\abs\det$ along the segment is at most twice the sum just
estimated.
\end{proof}

\begin{lemma}\label[lemma]{lem:lossphi}
There are an absolute constant $c_0'>0$ and constants $c,C$ such that for $x\in\R^m$ and $x'\in\C^m$ with
$\norm{x'}_\infty\le c_0'$
\begin{equation}\label{eq:lossphi}
 \abs{\varphi_B(x+x')}\le\exp\bigl(CwL^2\norm{x'}_2^2-cwL^{-2}\norm x_S^2\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $Z$ be as in the proof of \cref{lem:phi}. Then
\[
 \varphi_B(x+x')=\E\bigl(e^{-Z^\tp\im x'}e^{\ii Z^\tp(x+\re x')}\bigr)
 =\varphi_B(\ii\im x')\;\widetilde\E e^{\ii Z^\tp(x+\re x')},
\]
where under $\widetilde\E$ the colours have probabilities proportional to
$p_{Bj}$ times factors in $[e^{-4c_0'},e^{4c_0'}]$. By \eqref{eq:phi} the first factor is at most
$\exp(CwL^2\norm{x'}_\infty^2)$. Let $\tilde p_j$ be the new probabilities and
$\psi=x+\re x'$. In the formula for the square of the modulus of a weighted mean of unit complex numbers
keep only the pairs $\{0,j\}$:
\[
 \bigl|\widetilde\E e^{\ii Z^\tp\psi}\bigr|^2
 \le1-2\sum_{j\ge1}\tilde p_0\tilde p_j\bigl(1-\cos(\psi_j/s_j)\bigr)
 \le1-c\sum_{j\ge1}p_{B0}\frac{p_{Bj}}{s_j^2}\norm{\psi_j}^2
 \le1-cwL^{-2}\norm\psi_S^2 .
\]
Here $\norm{\psi_j}$ is the distance from $\psi_j$ to $2\pi s_j\Z$. Finally
$\norm\psi_S^2\ge\frac12\norm x_S^2-\norm{x'}_2^2$, and $1-\tau\le e^{-\tau}$.
\end{proof}

\begin{proposition}\label[proposition]{prop:comparison}
There is a constant $C_3$ depending on $t,q,\alpha,P$, but not on
the choice of $c_2,C_2$, such that for large $n$
\begin{equation}\label{eq:comparison}
\begin{split}
 \abs{\cJ(y)}\le\abs{\cJ(y^0)}\exp\Bigl(&-cL^{-2}g\norm u_2^2
 +C_3L^{C_3}w\sum_{a\in\mathsf G}z_a\norm{y_a}_2^2\\
 &+\pL(r+gr^3+gr^4)\abs{\mathsf B}\Bigr).
\end{split}
\end{equation}
\end{proposition}
\begin{proof}
The determinants are compared in \eqref{eq:local2}. If $B$ is not touched, the arguments of
$\varphi_B$ in $\cJ(y)$ and $\cJ(y^0)$ are $y^0_B+\mathbf h_B$ and $y^0_B+\mathbf h^0_B$. Both, and the segment
between them, are $O(r)$ in the norm $\norm\cdot_\infty$. By \eqref{eq:phi}, the logarithms
differ by at most $CwL^2r\norm{(\mathbf h-\mathbf h^0)_B}_\infty$. Sum over $B$. Each $a$ is in at most $d$
blocks, so by \eqref{eq:local1} the total is at most
$\pL wrd\,r^2\abs{\mathsf B}=\pL gr^3\abs{\mathsf B}$.

Let $B$ be touched. In $\cJ(y)$ the argument is $u_B+(y^0_B+\mathbf h_B)$. Apply
\eqref{eq:lossphi} with $x=u_B$ and $x'=y^0_B+\mathbf h_B$, where
$\norm{x'}_2^2\le2\norm{y^0_B}_2^2+\pL r^4$. In $\cJ(y^0)$ the argument is $y^0_B+\mathbf h^0_B$, and \eqref{eq:phi} gives
\[
 \abs{\varphi_B(y^0_B+\mathbf h^0_B)}\ge\exp\bigl(-CwL^2\norm{y^0_B}_2^2-\pL wr^4\bigr).
\]
The errors $\pL wr^4$ add up to $\pL gr^4\abs{\mathsf B}$. By the Cauchy--Schwarz inequality
\[
 \sum_{B\text{ touched}}\norm{y^0_B}_2^2\le b\sum_{a\in\mathsf G}z_a\norm{y_a}_2^2 .
\]
The coefficient of this sum is $CwL^2$ with $C$ independent of $\eta$. The gain from the
touched blocks is $cwL^{-2}\sum\norm{u_B}_S^2$, which is at least
$cL^{-2}g\norm u_2^2$ by \cref{lem:energy}.
\end{proof}

By \cref{lem:enlarge}(1), $\abs{\mathsf B}\le\pL\abs F$, and $gr^2=g^{1/2}$.
The last term in \eqref{eq:comparison} is at most
$\pL(1/(gr)+r+r^2)\,gr^2\abs F\le\pL n^{-\alpha/4}g^{1/2}\abs F$. By
\cref{lem:energy} and \eqref{eq:absorb} it is at most half of the gain. Hence, with another $c>0$,
\begin{equation}\label{eq:clean}
 \abs{\cJ(y)}\le\abs{\cJ(y^0)}\exp\Bigl(-cL^{-2}g^{1/2}\abs F
  +C_3L^{C_3}w\sum_{a\in\mathsf G}z_a\norm{y_a}_2^2\Bigr).
\end{equation}

\subsection{Integration}\label{ss:integration}
The point $y^0$ lies in the box $Q_0$. By \eqref{eq:central},
\[
 \abs{\cJ(y^0)}\le2e^{C_*}\exp\Bigl(-\frac g2(y^0)^\tp H_*y^0\Bigr).
\]
Let $H_{\mathsf G}$ be the principal
block of $H_*$ on $\mathsf G\times\{1,\dots,m\}$, and let
\[
 E_{\mathsf G}=2C_3L^{C_3}\diag\bigl(z_a/d\bigr)_{a\in\mathsf G,\,1\le j\le m}.
\]
Since $g=wd$, the last term in \eqref{eq:clean} is $\frac g2(y^0)^\tp E_{\mathsf G}y^0$. By \cref{lem:enlarge}(2),
$E_{\mathsf G}\preceq2C_3L^{C_3}\eta I$. We now choose $\eta=c_2L^{-C_2}$ so small that
$0\preceq E_{\mathsf G}\preceq\frac12H_{\mathsf G}$. This is possible by
\cref{lem:hstar} because $C_3$ does not depend on $\eta$. Using
$-\log(1-\tau)\le2\tau$ for $0\le\tau\le\frac12$ on the eigenvalues of
$H_{\mathsf G}^{-1/2}E_{\mathsf G}H_{\mathsf G}^{-1/2}$, we get
\begin{equation}\label{eq:detG}
 \log\frac{\det H_{\mathsf G}}{\det(H_{\mathsf G}-E_{\mathsf G})}
 \le2\tr(H_{\mathsf G}^{-1}E_{\mathsf G})
 \le\pL\,\frac1d\sum_{a\in\mathsf G}z_a\le\pL\abs{\mathsf B},
\end{equation}
by \cref{lem:enlarge}(3).

Fix $\zeta\in\Gamma_S$ and a set $F$ with $\abs F=f\ge1$, and integrate $\abs\cJ$ over
the points $\theta$ with these data. We enlarge the range of the coordinates in $\mathsf G$ to $\R$. They
contribute at most
\[
 2e^{C_*}\int\exp\Bigl(-\frac g2x^\tp(H_{\mathsf G}-E_{\mathsf G})x\Bigr)dx
 =2e^{C_*}\Bigl(\frac{2\pi}g\Bigr)^{m\abs{\mathsf G}/2}\det(H_{\mathsf G}-E_{\mathsf G})^{-1/2}.
\]
Compare this with $Z=(2\pi/g)^{D/2}(\det H_*)^{-1/2}$. The Schur complement of $H_{\mathsf G}$ in $H_*$ is at most
the block of $H_*$ on $\mathsf B$, so
$\det H_*/\det H_{\mathsf G}\le(bL)^{m\abs{\mathsf B}}$. With \eqref{eq:detG} the contribution is at most
$2e^{C_*}Z\exp(\pL\abs{\mathsf B}\log n)$. The coordinates in $\mathsf B$ have
ranges of length $2\pi s_j\le2\pi w^{-1/2}\le2\pi d^{1/2}$, because $wd=g\ge1$. They contribute a factor of the same form. So for given
$\zeta$ and $F$ the integral of $\abs\cJ$ is at most
\[
 2e^{C_*}Z\exp\bigl(-cL^{-2}g^{1/2}f+\pL f\log n\bigr).
\]
There are at most $N^f$ sets $F$ of size $f$. By \eqref{eq:absorb} and $g\ge n^\alpha$ the gain
$cL^{-2}g^{1/2}f$ exceeds twice the sum of $\pL f\log n$ and $f\log N$ for large $n$, and the sum over
$f\ge1$ is $O(n^{-P-1})e^{C_*}Z$. Finally sum over the $K^m$ elements $\zeta$. Together
with \eqref{eq:boxes} this proves \eqref{eq:target}, and hence
\cref{thm:general}. At this point all constants are determined, and we fix $\delta$ so that
\eqref{eq:absorb} holds.\qed

\section{Probabilities with prescribed expected degrees}\label{sec:realizing}

We prove the part of \cref{thm:count} that was left open.

\begin{proposition}\label[proposition]{prop:realize}
There are $c_3\in(0,1)$ and $n_0$, depending on $t,q$ only, such that the following holds for
$n\ge n_0$. Let $\cE$ satisfy \eqref{eq:host}, let $0<p<1$, $p_*=\min(p,1-p)$,
and let $k\in\R^\cA$ satisfy $\abs{k_a-pd_a}\le c_3p_*d$ for all
$a$. Then there is a unique $u\in\R^\cA$ with
\begin{equation}\label{eq:system}
 \sum_{B\in\cE,\,B\supset a}\sigma(u_B)=k_a\quad(a\in\cA),\qquad
 \sigma(x)=\frac1{1+e^{-x}} .
\end{equation}
It satisfies $e^{-1}\le\sigma(u_B)/p\le e$ and
$e^{-1}\le(1-\sigma(u_B))/(1-p)\le e$ for all $B\in\cE$.
\end{proposition}
\begin{proof}
Let $\Phi(u)\in\R^\cA$ be the left side of \eqref{eq:system}. It is the gradient of
$\sum_{B\in\cE}\log(1+e^{u_B})$, which is strictly convex because $A$ is
injective. This gives uniqueness.

Let $u^0$ be the constant vector with $\sigma(u^0_B)=p$, that is,
$u^0_a=b^{-1}\log(p/(1-p))$. Then $\Phi(u^0)_a=pd_a$. We solve the differential equation
\begin{equation}\label{eq:ode}
 \dot u(s)=\partial\Phi(u(s))^{-1}(k-\Phi(u^0)),\qquad u(0)=u^0 ,
\end{equation}
where $\partial\Phi(u)=A^\tp\diag(\sigma'(u_B))A$ is positive definite. As long as the solution exists,
$\Phi(u(s))=\Phi(u^0)+s(k-\Phi(u^0))$. Let $v=p(1-p)=\sigma'(u_B^0)$. Since
$(\log\sigma')'=1-2\sigma$ has absolute value at most $1$, in the region
\[
 \mathcal U=\{u:\abs{u_B-u_B^0}\le1\text{ for all }B\in\cE\}
\]
we have $e^{-1}v\le\sigma'(u_B)\le ev$. By \cref{cor:plain} there is a constant $C_4=C_4(t,q)$ with
$\norm{\partial\Phi(u)^{-1}\mathbf f}_\infty\le C_4(vd)^{-1}\norm{\mathbf f}_\infty$ for $u\in\mathcal U$. As $v\ge p_*/2$,
\[
 \norm{\dot u}_\infty\le\frac{C_4}{vd}\,c_3p_*d\le2C_4c_3\le\frac1{2b}
 \qquad\text{if }c_3\le\frac1{4bC_4}.
\]
So for $s\le1$ we have $\abs{u_B(s)-u^0_B}\le\frac12$ as long as the solution stays in
$\mathcal U$. It therefore never reaches the boundary of $\mathcal U$ and exists up to $s=1$, where
$\Phi(u(1))=k$.

The last bounds hold for $\abs{u_B-u_B^0}\le1$ because $\log\sigma$ and
$\log(1-\sigma)$ have derivatives of absolute value at most $1$.
\end{proof}

\begin{remark}
For unequal expected degrees beyond \eqref{eq:near}, and for more than two
colours, \cref{thm:general} with \eqref{eq:exponential} gives the number of
colourings whenever suitable probabilities are known. Deciding which
families of degrees admit them is not addressed here. For $t=1$
this question is treated in \cite{GIMM}.
\end{remark}

\section{Evaluating the corrections}\label{sec:corrections}

In this section $\cE=\cB$, there is one colour besides $0$, and $p_B=p=\lambda/d$. As in the introduction,
$v=p(1-p)$, $\Pi=A(A^\tp A)^{-1}A^\tp$ is the projection onto the image of
$A$, and $\xi$ is a centred Gaussian vector with covariance $\Pi/v$. By symmetry,
$\Pi_{BC}$ depends only on $\abs{B\cap C}$. The trace of $\Pi$ is $N$, so its diagonal entries are
\[
 h_0':=N/M=b/d .
\]
The constant vector is in the image of $A$, hence
$\sum_C\Pi_{BC}=1$ for all $B$. The first cumulants are
\begin{equation}\label{eq:kappas}
\begin{gathered}
 \kappa_2=v,\quad\kappa_3=v(1-2p),\quad\kappa_4=v(1-6v),\\
 \kappa_5=v(1-2p)(1-12v),\quad\kappa_6=v(1-30v+120v^2),
\end{gathered}
\end{equation}
by the rule $\kappa_{r+1}=v\,d\kappa_r/dp$. Note that $(1-2p)^2=1-4v$.

\subsection{The first correction}

\begin{lemma}\label[lemma]{lem:gammaone}
For fixed $t<q$, uniformly in $p$,
\[
 \gamma_1=-\frac{M}{4}\Bigl(\frac bd\Bigr)^2-\frac{1-4v}{12v}\sum_{B,C}\Pi_{BC}^3,
 \qquad \sum_{B,C}\Pi_{BC}^3=\frac Nd\Bigl(1+O\Bigl(\frac1n\Bigr)\Bigr).
\]
\end{lemma}
\begin{proof}
The coefficient of $z^2$ in \eqref{eq:recipe} for $j=1$ is the mean of
$\frac{\kappa_4}{24}\sum_B\xi_B^4$ plus half the mean of the square of
$\frac{\ii^3\kappa_3}6\sum_B\xi_B^3$. We have $\E\xi_B^4=3h_0'^2/v^2$ and
\[
 v^3\,\E\xi_B^3\xi_C^3=9h_0'^2\Pi_{BC}+6\Pi_{BC}^3 .
\]
Hence
\[
 \gamma_1=\frac{M\kappa_4h_0'^2}{8v^2}
  -\frac{\kappa_3^2}{72v^3}\Bigl(9h_0'^2M+6\sum_{B,C}\Pi_{BC}^3\Bigr).
\]
Insert \eqref{eq:kappas}. The terms with $h_0'^2M$ add up to
$\frac{(1-6v)-(1-4v)}{8v}h_0'^2M=-\frac14h_0'^2M$.

For the sum of cubes, let $X=A^\tp A/d$. The entry of $X-I$ at $(a,a')$ is $0$ for $a=a'$, and is
at most $d^{-1}\binom{n-t-l}{q-t-l}=O(n^{-l})$ if $\abs{a'\setminus a}=l\ge1$. Since
$X^{-1}-I=-X^{-1}(X-I)$ and $X^{-1}$ has bounded line sums by
\cref{cor:plain}, the entries of $X^{-1}-I$ are $O(1/n)$. Therefore
\[
 \Pi_{BC}=\frac1d\sum_{a\subset B,\,a'\subset C}(X^{-1})_{aa'}=P_{BC}+O\Bigl(\frac1{dn}\Bigr),
 \qquad P_{BC}=\frac1d\binom{\abs{B\cap C}}t .
\]
We have $\sum_{B,C}\Pi_{BC}^2=\tr\Pi=N$. Also $\sum_{B,C}P_{BC}^2=O(N)$, because
$P_{BC}\le b/d$ and $\sum_CP_{BC}=b$. Replacing $\Pi$ by $P$ in the
sum of cubes thus costs $O(N/(dn))$. For given $B$, the number of $C$ with $\abs{B\cap C}=t$
is $b\binom{n-q}{q-t}=bd(1+O(1/n))$, and $O(d/n)$ sets $C$ have a larger intersection with $B$. So
$\sum_{B,C}P_{BC}^3=Mbd\cdot d^{-3}(1+O(1/n))$, and $Mb=Nd$.
\end{proof}

With $M(b/d)^2=bN/d$ this is \eqref{eq:gammaone}. Both terms of
\eqref{eq:gammaone} are negative or zero.

\begin{proof}[Proof of \cref{cor:threshold}]
Take $P=q$ in \cref{thm:main}. Since $\gamma_j=O(N/\ls^j)$ and $\ls\ge1$, the terms with
$j\ge2$ contribute $O(N/\ls^2)$. Put $p_*=\min(p,1-p)=\ls/d$, so that
$p_*/2\le v\le p_*$. The upper bound
$\abs{\gamma_1}\le CN/\ls$ is clear. If $p_*\le1/4$, then $1-4v\ge1/4$ and the
second term in \eqref{eq:gammaone} is at most $-cN/(dp_*)=-cN/\ls$. If $p_*>1/4$ the first term is
$-bN/(4d)\le-cN/\ls$. Hence the logarithm of the ratio is $\gamma_1(1+O(1/\ls))+O(n^{-q})$.
It tends to $0$ if and only if $N/\ls\to0$. Finally $\ls\le d/2=O(n^{q-t})$, which is $O(n^t)$ for
$q\le2t$.
\end{proof}

For $q=2t$ and $p$ bounded away from $0$ and $1$, $N/d=1+O(1/n)$ and the correction factor is
$\exp(-\frac b4-\frac{1-4v}{12v})$ up to a factor $1+O(1/n)$. For $(t,q)=(1,2)$ and such $p$ one finds
\[
 D_{1,2}(n,\lambda)=\bigl(1+O(1/n)\bigr)\sqrt2\,\bigl(2\pi v(n-1)\bigr)^{-n/2}
 \exp\Bigl(\binom n2H(p)+\frac13-\frac1{12v}\Bigr),
\]
which by Stirling's formula agrees with the formula
$\sqrt2\,e^{1/4}(p^p(1-p)^{1-p})^{\binom n2}\binom{n-1}{\lambda}^n$ of McKay and Wormald~\cite{MW}.

\subsection{Triple systems: the projection}
Now $t=2$, $q=3$, $d=n-2$, $b=3$. Write $\pi_i=\Pi_{BC}$ for $\abs{B\cap C}=i$.

\begin{lemma}\label[lemma]{lem:pi}
For $n\ge6$
\[
 \pi_3=\frac3{n-2},\quad\pi_2=\frac{n-5}{(n-2)(n-3)},\quad
 \pi_1=\frac{-2\pi_2}{n-4},\quad\pi_0=\frac{-3\pi_1}{n-5},
\]
and
\[
 \gamma_1=-\frac{3(n+1)}8-\frac{1-4v}{24v}(n+3)+O\Bigl(\frac1{nv}\Bigr).
\]
\end{lemma}
\begin{proof}
The diagonal gives $\pi_3$. Since $\Pi A=A$, the sum of $\Pi_{BC}$ over the $C$
containing a fixed pair is $1$ if the pair lies in $B$ and $0$ otherwise. For
pairs with $2$, $1$ and $0$ points in $B$ this says that
\[
 \pi_3+(n-3)\pi_2=1,\qquad 2\pi_2+(n-4)\pi_1=0,\qquad 3\pi_1+(n-5)\pi_0=0 .
\]
We have $M\pi_3^2=\frac{3n(n-1)}{2(n-2)}=\frac{3(n+1)}2+O(1/n)$. Next,
\[
 \sum_{B,C}\Pi_{BC}^3=M\sum_{i=0}^3\binom3i\binom{n-3}{3-i}\pi_i^3 .
\]
The term $i=3$ is $\frac{27n(n-1)}{6(n-2)^2}=\frac92+O(1/n)$. The term $i=2$ is
\[
 \frac{n(n-1)(n-5)^3}{2(n-2)^2(n-3)^2}=\frac n2-3+O\Bigl(\frac1n\Bigr).
\]
The terms $i=1$ and $i=0$ are $O(1/n)$ and $O(1/n^3)$. So the sum is $\frac{n+3}2+O(1/n)$. Use \cref{lem:gammaone}.
\end{proof}

\subsection{Triple systems: the second correction}
We compute $\gamma_2$ from Wick's formula. Let $\mathbf r=(r_1\le\dots\le r_k)$ be a list of
integers $r_i\ge3$ with $\sum_i(r_i-2)=4$. Give vertex $i$ of a graph $r_i$ labelled half-edges, and
pair up all the half-edges, loops and multiple edges being allowed. This gives
a multigraph with vertices $1,\dots,k$ and $\frac12\sum r_i=k+2$ edges. For a multigraph $\mathsf H$ put
\begin{equation}\label{eq:weight}
 \Omega(\mathsf H)=\sum_{B_1,\dots,B_k\in\cB}\ \prod_{ij\in E(\mathsf H)}\Pi_{B_iB_j},
\end{equation}
where a loop at $i$ gives the factor $\Pi_{B_iB_i}$ and edges are counted with multiplicity.
The Gaussian moments are sums over pairings. Taking the logarithm
keeps the connected multigraphs only, since the sum \eqref{eq:weight} factorizes over the
components. Hence
\begin{equation}\label{eq:wick}
 \gamma_2=\sum_{\mathbf r}\frac{\prod_i\kappa_{r_i}}{v^{k+2}}\,T_{\mathbf r}(n),\qquad
 T_{\mathbf r}(n)=\frac{(-1)^{k+2}}{\prod_ir_i!\prod_s\mu_s!}
 \sum_{\mathsf H}w_{\mathbf r}(\mathsf H)\,\Omega(\mathsf H),
\end{equation}
where $\mu_s$ is the number of $i$ with $r_i=s$, the inner sum is over the connected multigraphs up to
isomorphism, and $w_{\mathbf r}(\mathsf H)$ is the number of pairings that give a
multigraph isomorphic to $\mathsf H$.

Every connected multigraph decomposes into \emph{pieces}: its loops, its bridges, and
the remaining maximal $2$-connected submultigraphs, which have at least two vertices and contain no bridge. Let
$\nu(\mathsf H)$ be the number of pieces that are not bridges.

\begin{lemma}\label[lemma]{lem:diagram}
For a fixed connected multigraph $\mathsf H$ with $k$ vertices and $e$ edges,
\[
 \Omega(\mathsf H)=M\,n^{-(e-k+1)}\bigl(3^{\nu(\mathsf H)}+O(1/n)\bigr).
\]
\end{lemma}
\begin{proof}
For a connected multigraph the sum over the other blocks with $B_1$ fixed does not depend on
$B_1$, nor on which vertex is chosen for the fixed block, by the symmetry under permutations of
$[n]$. So $\Omega(\mathsf H)/M$ is the product of
the same quantity over the pieces. A bridge gives $\sum_C\Pi_{BC}=1$ and a loop gives
$\pi_3=\frac3n(1+O(\frac1n))$.

Let $\mathsf H$ now be a piece with $k\ge2$ vertices that is not a bridge. It is $2$-connected, loopless
and bridgeless. By \cref{lem:pi}, $\pi_i=O(n^{-\beta_i})$ with $(\beta_0,\beta_1,\beta_2,\beta_3)=(3,2,1,1)$, so that
$\beta_i\ge\max(1,3-i)$, and $\pi_2=\frac1n(1+O(\frac1n))$. Divide the $k$-tuples
$(B_1,\dots,B_k)$ with $B_1$ given into finitely many types up to permutations of
$[n]$. A type whose union has $\mathsf u$ points contains $O(n^{\mathsf u-3})$
tuples. Let $\mathsf T$ be a spanning tree, explored from the root $1$ or from any other vertex. Along
an edge of $\mathsf T$ the new block brings at most $3-i$ new points, where $i$ is the size of
its intersection with the parent block. The other edges cost at least
one each. So
\begin{equation}\label{eq:cost}
 \sum_{\text{edges}}\beta\ \ge\ (\mathsf u-3)+(e-k+1).
\end{equation}
The types for which \eqref{eq:cost} is strict contribute $O(n^{-(e-k+1)-1})$.

Suppose there is equality in \eqref{eq:cost}. Then there is equality for every spanning tree and every root. Every edge is
missed by some spanning tree, because $\mathsf H$ has no bridge. So every edge has $\beta=1$, and adjacent blocks
share at least two points. Every vertex $i$ is the last one explored for a
suitable tree and root, because $\mathsf H$ is $2$-connected. By equality, $B_i$ brings exactly one
new point, which lies in no other block. If $i,j$ are adjacent, $B_i\cap B_j$ has at least two points and contains neither private point.
So $B_i$ and $B_j$ have the same remaining pair of points. By connectedness all the
blocks consist of one common pair and distinct private points. Conversely, such tuples give equality in \eqref{eq:cost}. For given $B_1$ there are
$3(n-3)(n-4)\cdots(n-k-1)$ of them, each with product $\pi_2^e$. The sum is $3n^{k-1-e}(1+O(1/n))$.
\end{proof}

In \eqref{eq:wick} we have $e-k+1=3$, and $M=\frac{n^3}6(1+O(\frac1n))$. Hence
$\Omega(\mathsf H)=3^{\nu(\mathsf H)}/6+O(1/n)$. \Cref{tab:diagrams} lists all connected multigraphs for the five
possible lists $\mathbf r$. Here $\mathsf D_s$ denotes two vertices joined by $s\ge2$ edges, $\mathsf T_{122}$ a triangle
with edge multiplicities $1,2,2$, $\mathsf C_{1212}$ a $4$-cycle with multiplicities $1,2,1,2$, and $\mathsf K_4$ the complete graph.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}llrrcr@{}}
\toprule
$\mathbf r$ & pieces that are not bridges & $w_{\mathbf r}(\mathsf H)$ & $\nu$ & sum $S_{\mathbf r}=\sum w_{\mathbf r}3^\nu/6$ & $T_{\mathbf r}$\\
\midrule
$6$ & three loops & $15$ & $3$ & $135/2$ & $-3/32$\\
\addlinespace
$3,5$ & $\mathsf D_3$, one loop & $60$ & $2$ & & \\
 & three loops & $45$ & $3$ & $585/2$ & $13/32$\\
\addlinespace
$4,4$ & $\mathsf D_2$, two loops & $72$ & $3$ & & \\
 & $\mathsf D_4$ & $24$ & $1$ & $336$ & $7/24$\\
\addlinespace
$3,3,4$ & $\mathsf T_{122}$ & $216$ & $1$ & & \\
 & $\mathsf D_2$, two loops (at a $3$ and at the $4$) & $216$ & $3$ & & \\
 & triangle with multiplicities $2,1,1$, one loop & $216$ & $2$ & & \\
 & $\mathsf D_3$, one loop & $144$ & $2$ & & \\
 & three loops & $108$ & $3$ & $2106$ & $-39/32$\\
\addlinespace
$3,3,3,3$ & triangle with multiplicities $2,1,1$, one loop & $3888$ & $2$ & & \\
 & $\mathsf C_{1212}$ & $1944$ & $1$ & & \\
 & $\mathsf D_2$, two loops & $1944$ & $3$ & & \\
 & $\mathsf K_4$ & $1296$ & $1$ & & \\
 & three loops & $648$ & $3$ & $19116$ & $59/96$\\
\bottomrule
\end{tabular}
\medskip
\caption{The connected multigraphs for the second correction. The total numbers
of pairings are $15$, $105$, $96$, $900$ and $9720$. The last column is
$T_{\mathbf r}=\lim_nT_{\mathbf r}(n)=(-1)^kS_{\mathbf r}/(\prod r_i!\prod\mu_s!)$.}
\label{tab:diagrams}
\end{table}

The numbers $w_{\mathbf r}$ are products of elementary choices. For
instance, to get $\mathsf K_4$ one assigns at each vertex the three half-edges to the three
neighbours, in $6^4=1296$ ways. For $\mathsf C_{1212}$ there are $3$
choices of the pairs of vertices joined by double edges, $2$ ways to
place the two single edges, $3^4$ choices of the half-edges
on single edges and $2^2$ ways to join the double edges, in total
$1944$. As a check, the sum of the $w_{\mathbf r}$ is the number of connected pairings. These numbers are
\[
 5!!=15,\quad 7!!=105,\quad 7!!-3^2=96,\quad 9!!-15\cdot3=900,\quad 11!!-3\cdot15^2=9720 .
\]

\begin{lemma}\label[lemma]{lem:gammatwo}
For $t=2$, $q=3$ and $\ls\ge1$,
\[
 \gamma_2=\frac1{12v}-\frac23+O\Bigl(\frac1{nv^2}\Bigr).
\]
\end{lemma}
\begin{proof}
Each $\kappa_r$ is $v$ times a bounded function, so $\prod_i\kappa_{r_i}/v^{k+2}=O(v^{-2})$. By
\cref{lem:diagram} we may replace $T_{\mathbf r}(n)$ in \eqref{eq:wick} by its limit at a cost $O(1/(nv^2))$. With
\eqref{eq:kappas},
\begin{align*}
 \gamma_2={}&\frac1{v^2}\Bigl[-\frac3{32}(1-30v+120v^2)+\frac{13}{32}(1-4v)(1-12v)
  +\frac7{24}(1-6v)^2\\
 &\qquad-\frac{39}{32}(1-4v)(1-6v)+\frac{59}{96}(1-4v)^2\Bigr]
 +O\Bigl(\frac1{nv^2}\Bigr).
\end{align*}
In the bracket the constant terms cancel, the coefficient of $v$ is $\frac1{12}$, and that of
$v^2$ is $-\frac23$.
\end{proof}

\begin{proof}[Proof of \cref{thm:triples}]
The divisibility conditions \eqref{eq:divisible} for $i=0,1,2$ read
$3\mid\lambda\binom n2$, $2\mid\lambda(n-1)$ and $1\mid\lambda$. Here $h_0=1$, $h_1=n-1$
and $h_2=\binom n2-n$, so that
\[
 K=3\cdot2^{n-1},\qquad
 \det(A^\tp A)=3(n-2)\,[2(n-3)]^{n-1}(n-4)^{\binom n2-n},
\]
and $\mathcal G_{2,3}(n,\lambda)$ is the first factor in \eqref{eq:triples} times $\exp(\binom n3H(p))$.
Apply \cref{thm:main} with $\alpha=\frac23$, $P=1$ and $J=5$. The terms with $j\ge3$ contribute
$O(n^2/\ls^3)$. We have $p_*/2\le v\le p_*=\ls/(n-2)$. So the errors in
\cref{lem:pi,lem:gammatwo} are $O(1/\ls)$ and $O(n/\ls^2)$. Both are $O(n^2/\ls^3)$, and so is
$n^{-P}=1/n$, because $\ls\le n$. It remains to add up
\begin{align*}
 \gamma_1+\gamma_2&=-\frac{3(n+1)}8-\frac{n+3}{24v}+\frac{n+3}6+\frac1{12v}-\frac23
  +O\Bigl(\frac{n^2}{\ls^3}\Bigr)\\
 &=-\frac{(5+1/v)\,n+13+1/v}{24}+O\Bigl(\frac{n^2}{\ls^3}\Bigr),
\end{align*}
and $n^2/\ls^3\to0$ by assumption.
\end{proof}

For smaller $\ls$ one needs more terms. If $\ls\ge n^{\alpha}$, the terms with $j\le2/\alpha$
suffice for a relative error $o(1)$. The same method, with the exact values of $\pi_i$, gives each of them by
a finite sum over multigraphs.

\section{Small orders}\label{sec:numerics}

\Cref{tab:numerics} compares \eqref{eq:triples} with the exact number of
simple $2$-$(n,3,\lambda)$ designs for $6\le n\le12$. We list $\lambda\le(n-2)/2$, since
complementation replaces $\lambda$ by $n-2-\lambda$. For $n=8$ there is no
admissible $\lambda$ with $0<\lambda<6$. For $n=12$ the admissible value $\lambda=4$ is
missing, because we did not compute the exact number.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrcrlcc@{}}
\toprule
$n$ & $\lambda$ & $p$ & exact number & formula \eqref{eq:triples} & exact/formula & $n^2/\lambda^3$\\
\midrule
$6$ & $2$ & $0.500$ & $12$ & $2.556\cdot10^{1}$ & $0.469$ & $4.5$\\
$7$ & $1$ & $0.200$ & $30$ & $2.850\cdot10^{1}$ & $1.053$ & $49.0$\\
$7$ & $2$ & $0.400$ & $120$ & $3.398\cdot10^{2}$ & $0.353$ & $6.1$\\
$9$ & $1$ & $0.143$ & $840$ & $9.016\cdot10^{2}$ & $0.932$ & $81.0$\\
$9$ & $2$ & $0.286$ & $1929816$ & $2.611\cdot10^{6}$ & $0.739$ & $10.1$\\
$9$ & $3$ & $0.429$ & $108001320$ & $1.687\cdot10^{8}$ & $0.640$ & $3.0$\\
$10$ & $2$ & $0.250$ & $1301946240$ & $1.675\cdot10^{9}$ & $0.777$ & $12.5$\\
$10$ & $4$ & $0.500$ & $21795478264980$ & $3.131\cdot10^{13}$ & $0.696$ & $1.6$\\
$11$ & $3$ & $0.333$ & $280957383636955200$ & $3.771\cdot10^{17}$ & $0.745$ & $4.5$\\
$12$ & $2$ & $0.200$ & $42441661637458650$ & $5.083\cdot10^{16}$ & $0.835$ & $18.0$\\
\bottomrule
\end{tabular}
\medskip
\caption{Exact numbers of simple triple systems and the values of \eqref{eq:triples}
without its error factor.}
\label{tab:numerics}
\end{table}

The agreement is moderate, and in the rows $(6,2)$ and $(7,2)$ the formula is too large by
factors of about $2$ and $3$. This does not contradict the theorem. The last column shows the quantity
that controls the relative error. It is not small for any row, and the implied constant is not $1$. For
$\lambda$ close to $n/2$ the error is $O(1/n)$, and in the rows
$(6,2)$, $(9,3)$, $(10,4)$ the ratio moves towards $1$, but orders up to $12$ are too small to see
the limit. The rows with $\lambda=1$ count Steiner triple systems. They are included for completeness only:
index one is outside the range of the theorem for every large $n$, and the good
agreement there is a coincidence of small orders. What the table does show is
the size of the corrections. Without the second exponential in \eqref{eq:triples} the ratios would
lie between $0.001$ and $0.025$.

A check of the general formula is easier for graphs, $(t,q)=(1,2)$, where \eqref{eq:main} with
$J=1$ has relative error $O(1/n)$ at constant density. For $(n,\lambda)=(8,3)$, $(12,5)$ and $(16,7)$ the
ratio of the exact number of regular graphs to this value is $0.951$, $0.973$ and $0.981$.

The exact numbers of triple systems were obtained by a C++ program that
removes one point at a time and stores the numbers for the remaining
multiplicities up to relabelling. The number for $(n,\lambda)=(11,3)$ comes from a second program, which works in parts and
uses less memory. A Python program recomputes the values of the formulas and the smaller
exact numbers, checks \cref{lem:basis,lem:det} in small cases, and
evaluates \cref{tab:diagrams} independently, by running over all
configurations of triples. All three are in \programsplace.

\leansection
\section*{Use of artificial intelligence}

The author directed the project. Astra 6.3, used through Codex,
developed the results and the proofs. Claude Opus 5.6 (Anthropic)
reviewed the arguments, recomputed small cases, and wrote the manuscript and the Lean
formalization. During the writing it also added \cref{prop:realize}, which removes an
assumption from the count with unequal degrees, the range of $\lambda$
in \cref{thm:triples}, \cref{cor:threshold}, and the evaluation by hand
of the second correction in \cref{sec:corrections}.
Separate sessions of Claude Opus 5.6 reviewed the manuscript and audited the formal statements.
No human expert has reviewed the proofs.

\end{document}